\ifdefined\newcounteralias
  \makeatletter
  \AddToHook{package/thmtools/after}{%
    \IfPackageAtLeastTF{thmtools}{2023/05/05}{}{%
      \renewcommand*\thmt@autorefsetup{%
        \@xa\def\csname\thmt@envname autorefname\@xa\endcsname\@xa{\thmt@thmname}}%
    }%
  }
  \makeatother
\fi
\documentclass[a4paper,UKenglish,cleveref,autoref,thm-restate]{lipics-v2021}
\hideLIPIcs
\nolinenumbers

\title{Improving the Running Time of Deterministic Algorithms for Multiple-Choice Knapsack}
\titlerunning{Deterministic Multiple-Choice Knapsack}

\author{Klaus Jansen}{Kiel University, Department of Computer Science, Germany}{kj@informatik.uni-kiel.de}{https://orcid.org/0000-0001-8358-6796}{}
\author{Lis Pirotton}{Kiel University, Department of Computer Science, Germany}{lpi@informatik.uni-kiel.de}{https://orcid.org/0009-0001-4984-3696}{}
\authorrunning{K. Jansen and L. Pirotton}
\Copyright{Klaus Jansen and Lis Pirotton}

\funding{Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) – Project number 528381760.}



\usepackage{mathtools}
\usepackage{xspace}
\usepackage{csquotes}
\usepackage{booktabs}
\AtBeginDocument{\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/scsl}{}}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,calc}

\crefname{observation}{Observation}{Observations}
\Crefname{observation}{Observation}{Observations}

\newcommand{\vect}[1]{\boldsymbol{#1}}           
\newcommand{\vx}{\vect{x}}
\newcommand{\vy}{\vect{y}}
\newcommand{\vg}{\vect{g}}
\newcommand{\va}{\vect{a}}
\newcommand{\vsigma}{\vect{\sigma}}
\newcommand{\vtau}{\vect{\tau}}
\newcommand{\vkappa}{\vect{\kappa}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Oh}{O}
\newcommand{\Otilde}{\widetilde{O}}
\newcommand{\wmax}{w_{\max}}
\newcommand{\pmax}{p_{\max}}
\newcommand{\Lam}{\Lambda}
\newcommand{\ninf}{-\infty}
\newcommand{\mconv}{\oplus}                      
\newcommand{\calR}{\mathcal{R}}                   
\newcommand{\calA}{\mathcal{A}}                   
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calU}{\mathcal{U}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calT}{\mathcal{T}}                   
\newcommand{\frakB}{\mathfrak{B}}                 
\newcommand{\bb}{\bar{b}}                         
\newcommand{\bU}{\bar{U}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\mckp}{\textsc{Multiple-Choice Knapsack}\xspace}

\newcommand{\zoknapsack}{\textsc{0-1 Knapsack}\xspace}
\newcommand{\bknapsack}{\textsc{Bounded Knapsack}\xspace}
\newcommand{\subsetsum}{\textsc{Subset Sum}\xspace}
\newcommand{\threesum}{\textsc{3SUM}\xspace}

\begin{document}

\maketitle

\begin{abstract}
In \mckp, $n$ items with integer weights and real profits are partitioned into $m$ classes. We must select exactly one item per class to maximize total profit subject to a capacity constraint on the total weight.
Let $W$ and $P$ denote the maximum within-class weight and profit ranges, respectively.
Pawlewicz~\href{https://doi.org/10.4230/LIPIcs.ESA.2026.29}{[ESA~2026]} gave a deterministic $\Oh(n+W^4)$-time algorithm for sorted, undominated classes.
For rational profits, Vaughn~\href{https://arxiv.org/abs/2609.37449}{[arXiv~2026]} obtained a randomized algorithm with running time $\Otilde(n+W^2\min\{m,W\})$.

For every fixed $\varepsilon>0$, our deterministic algorithm runs in $\Oh(n+kW^{2+\varepsilon})$ time, where $k=\min\{m,2W\}$, and hence in $\Oh(n+W^{3+\varepsilon})$ time.
We adapt the \subsetsum construction of Chan~\href{https://doi.org/10.1137/1.9781611978971.131}{[SODA~2026]} to partition the classes into groups. Some optimum differs from a greedy selection in only a few classes per group. We then regroup partial solutions to control their net weight changes even when large positive and negative changes cancel.

We also reduce the problem to $(\max,+)$-convolution with witnesses.
Using the shortest-path algorithm of Chan, Itakura, Ma and Yu~\href{https://arxiv.org/abs/2610.42012}{[arXiv~2026]}, we obtain $\Oh(n+W^{2.99985+\varepsilon})$ time for arbitrary real profits.
For integral profits with $P=\Oh(W)$, the monotone convolution algorithm of Jin, Park, Saha and Xu~\href{https://doi.org/10.4230/LIPIcs.ICALP.2026.119}{[ICALP~2026]} yields $\Oh(n+W^{5/2+\varepsilon})$ time.
For integral profits of any range, pruning by profit change gives a running time of $\Oh(n+P^{3+\varepsilon})$ independent of $W$. Combining this pruning step with fast convolution improves the bound to $\Oh(n+P^{2.99985+\varepsilon})$.
All our algorithms recover an optimal selection of original items whenever the instance is feasible.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose we need one component of each of $m$ types. Each component has a weight and a profit, and the combined weight of the chosen components must stay within a given budget. Which selection maximizes total profit? This is the \mckp problem (MCKP).

\begin{definition}[\textrm{\mckp}]\label{def:mckp}
The input consists of a capacity $c\in\Z$ and $m\geq1$ nonempty, pairwise disjoint classes $N_1,\ldots,N_m$ containing $n=\sum_{i=1}^m |N_i|$ items in total. Item $j\in N_i$ has weight $w_{ij}\in\Z$ and profit $p_{ij}\in\R$.
The goal is to select one item $j_i\in N_i$ from every class to maximize $\sum_{i=1}^m p_{ij_i}$ subject to $\sum_{i=1}^m w_{ij_i}\leq c$.
\end{definition}

Researchers have studied MCKP since the 1970s~\cite{ChandraHW76,Nauss78,SinhaZ79}.
MCKP is NP-hard even with two items per class. To reduce the NP-hard \zoknapsack problem~\cite[Chapter~16]{KellererPP04} to MCKP, pair each item with a dummy of weight and profit zero. Choosing the dummy amounts to omitting the original item.
For nonnegative weights and $c\geq0$, the classical dynamic program takes $\Oh(n(c+1))$ time~\cite{Pisinger95,KellererPP04}.

Because every solution selects one item per class, subtracting the minimum weight in each class and adjusting the capacity preserves all feasible selections. The largest remaining weight is the \emph{maximum within-class weight range}. We write $W$ for this range and $P$ for the corresponding profit range, defined by
\[
  W=\wmax\coloneqq\max_{1\leq i\leq m}
       \bigl(\max_{j\in N_i} w_{ij}-\min_{j\in N_i}w_{ij}\bigr),
  \qquad
  P=\pmax\coloneqq\max_{1\leq i\leq m}
       \bigl(\max_{j\in N_i} p_{ij}-\min_{j\in N_i}p_{ij}\bigr).
\]
In the ordinary \zoknapsack special case with nonnegative data, $W$ and $P$ are the maximum item weight and profit. Algorithms for that case achieve $\Otilde(n+W^2)$ time, where $\Otilde$ suppresses polylogarithmic factors~\cite{Jin24,Bringmann24}. In MCKP, alternatives in the same class compete for a single place, which restricts the exchanges these algorithms use.

For sorted, undominated classes, Pawlewicz~\cite{Pawlewicz26} gave a deterministic $\Oh(n+W^4)$-time algorithm and asked whether the dependence on the ranges could be improved. Zhou~\cite{Zhou26a} and Vaughn~\cite{Vaughn26} subsequently gave randomized algorithms. For rational profits, Vaughn obtained a running time of $\Otilde(n+W^2\min\{m,W\})$. His algorithm assigns classes randomly to the leaves of a binary tree. With high probability, the differences between a fixed optimum and a greedy selection are spread across the tree, so each node needs only a short table of weight changes.

Can we achieve a cubic dependence on $W$ deterministically, up to an arbitrarily small increase in the exponent? We obtain a running time of $\Oh(n+W^{3+\varepsilon})$ for every fixed $\varepsilon>0$. Our algorithm constructs each partition from the input and preserves at least one optimum at every step. Faster convolution algorithms give the improvements in \cref{tab:results}.

\subsection{Our Results}\label{sec:contribution}

If $W=0$, the total weight is fixed and one scan suffices to check feasibility and select a most profitable item in every class. In the statements below we assume $W\geq1$.

\begin{restatable}{theorem}{mainthm}\label{thm:main}
For every fixed $\varepsilon>0$, \mckp can be solved deterministically in time
\[
  \Oh\bigl(n+kW^{2+\varepsilon}\bigr),
  \qquad k=\min\{m,2W\}.
\]
In particular, the running time is $\Oh(n+W^{3+\varepsilon})$.
\end{restatable}

When $m\leq 2W$, the bound is $\Oh(n+mW^{2+\varepsilon})$. The algorithm uses linear-time selection, dynamic programming and the method of conditional expectations. The constants in our running-time bounds may depend on the fixed value of $\varepsilon$.

One consequence concerns the convolution of many sequences. For two sequences $a,b$, the $(\max,+)$-convolution at $t$ is $\max_{i+j=t}(a_i+b_j)$. A \emph{witness} for a finite output is an index $i$ attaining this maximum together with $j=t-i$. For several sequences the maximum ranges over one index per sequence whose sum is $t$. Missing entries have value $-\infty$.

\begin{restatable}{corollary}{convcor}\label{cor:single-entry}
Let $z$ sequences be given by lists of their finite index--value pairs, with $n$ pairs in total. The finite values may be arbitrary real numbers. In each list the indices lie in some interval $[a,a+w]$.
Then one prescribed entry of their $(\max,+)$-convolution can be computed deterministically in time $\Oh(n + w^{3+\varepsilon})$ for every fixed $\varepsilon > 0$.
\end{restatable}

Our second algorithm uses convolutions in both steps. It works with \emph{monotone sequences}, whose finite entries form an interval and are nondecreasing there. The length is the number of finite entries. For integer entries the \emph{span} is the largest finite value minus the smallest. We assign the empty sequence length and span zero. If $P=0$, choosing a lightest item in every class is optimal whenever the instance is feasible. All remaining instances with integral profits have $P\geq1$.

\begin{restatable}{theorem}{fastthm}\label{thm:fast}
Fix constants $1\leq\rho\leq2$, $\varphi\geq0$ and $\alpha>0$, and let $\lambda=\max\{0,\rho/2+\varphi-1\}$.
Suppose that, for all integers $N,V\geq1$, the $(\max,+)$-convolution of two monotone sequences with integer entries, length at most $N$ and span at most $V$ can be computed deterministically with witnesses in time $\Oh(N^\rho V^\varphi)$.
Then \mckp with integral profits can be solved deterministically in time
\[
  \Oh\bigl(n+k^{1+\alpha+\lambda}W^\rho P^\varphi\log^\gamma(2W)\bigr)
\]
for a constant $\gamma$, where $k=\min\{m,2W\}$.
If the assumption holds with $\varphi=0$ for arbitrary monotone sequences of length at most $N$, the same result holds for arbitrary profits, with the factor $P^\varphi$ omitted.
\end{restatable}

For the quadratic convolution algorithm, $\rho=2$, $\varphi=0$ and $\lambda=0$. A power saving in the exponent $\rho$ gives the following bound.

\begin{restatable}{corollary}{arbcor}\label{cor:arbitrary}
Suppose the $(\max,+)$-convolution of two monotone sequences of length at most $N$ can be computed deterministically with witnesses in time $\Oh(N^\rho)$ for a constant $1\leq\rho<2$.
Then for every fixed $\varepsilon>0$, \mckp can be solved deterministically in time $\Oh(n+kW^{\rho+\varepsilon})$, where $k=\min\{m,2W\}$.
\end{restatable}

Chan, Itakura, Ma and Yu~\cite[Corollary~4.9]{ChanIMY26} give a deterministic $\Oh(s^{2.9997})$-time algorithm for all-pairs shortest paths (APSP) on real-weighted graphs. From this result we derive a convolution algorithm with witnesses and exponent $\rho=1.99985$.
Thus \cref{cor:arbitrary} gives a running time of $\Oh(n+kW^{1.99985+\varepsilon})$ for every fixed $\varepsilon>0$. This is truly subcubic in $W$ for $0<\varepsilon<0.00015$. We give the reduction and a further improvement using a later preprint~\cite{EssayagZ26} in \cref{sec:fast-proofs}.

For integer profits, the algorithm of Jin, Park, Saha and Xu~\cite{JinPSX26} for computing convolution values gives a stronger bound when the profit range is small. We recover witnesses while preserving the dependence on the span (\cref{sec:integer-witnesses}).

\begin{restatable}{corollary}{intcor}\label{cor:integral}
For every fixed $\varepsilon>0$, \mckp with integral profits can be solved deterministically in time $\Oh(n+kW^{1+\varepsilon}\sqrt P)$, where $k=\min\{m,2W\}$.
In particular, the running time is $\Oh(n+W^{5/2+\varepsilon})$ if $P=\Oh(W)$.
\end{restatable}

We apply Pawlewicz's profit-based pruning~\cite[Section~7]{Pawlewicz26} once before searching over profit thresholds. For integral profits and every fixed $\varepsilon>0$, this gives $\Oh(n+P^{3+\varepsilon})$ time independent of $W$ (\cref{thm:profit-parameter}). Applying the real-profit algorithm at each threshold improves the exponent to $2.99985+\varepsilon$ (\cref{sec:profit-parameter}). The threshold reduction also allows the ranges to exchange roles in \cref{cor:two-ranges}.

\begin{table}[tb]
\caption{Algorithms for one capacity. Here $k=\min\{m,2W\}$ and $\varepsilon>0$ is fixed. Pawlewicz assumes sorted, undominated classes. For Zhou's positive integer weights one may shift each class minimum to~1, which makes the maximum weight at most $W+1$. The exponent $1.99985$ follows from the shortest-path bound of Chan et al.~\cite{ChanIMY26}.}
\label{tab:results}
\centering
\begin{tabular}{@{}llll@{}}
\toprule
Reference & Profits & Running time & Deterministic \\
\midrule
Pawlewicz~\cite{Pawlewicz26} & real & $\Oh(n+W^4)$ & yes \\
Zhou~\cite{Zhou26a} & real via reduction & $\Otilde(n+W^3\sqrt{\min\{m,W\}})$ & no \\
Vaughn~\cite{Vaughn26} & rational & $\Otilde(n+W^2\min\{m,W\})$ & no \\
\cref{thm:main} & real & $\Oh(n+kW^{2+\varepsilon})$ & yes \\
\cref{cor:arbitrary} & real & $\Oh(n+kW^{1.99985+\varepsilon})$ & yes \\
\cref{cor:integral} & integral, $P=\Oh(W)$ & $\Oh(n+kW^{3/2+\varepsilon})$ & yes \\
\cref{thm:profit-parameter} & integral & $\Oh(n+P^{3+\varepsilon})$ & yes \\
\bottomrule
\end{tabular}
\end{table}

Zhou states MCKP for positive integer weights and profits. His reduction extends to real profits because it inserts their negatives directly into real-valued convolution sequences~\cite[Problem~4.20 and Theorem~4.21]{Zhou26a}. Vaughn states his MCKP result for rational profits. His input term is $\Oh(n\log(n+2))$ for unsorted classes and $\Oh(n)$ for sorted classes~\cite[Theorem~13]{Vaughn26}. After normalizing the weights, we can sort the items in $\Oh(n+W)$ time by counting sort (\cref{app:reference}).

\subparagraph*{Why signed changes are difficult.}
The greedy solution $\vg$ comes from the linear programming relaxation~\cite{Pawlewicz26,Vaughn26}. It is optimal for its own weight. The algorithm either reports that $\vg$ is optimal for the given capacity or leaves less than $W$ capacity unused. Replacing the chosen item of a class by an item of a different weight changes the total weight by a signed integer between $-W$ and $W$. A \emph{proximity bound} shows that some optimum uses at most $k$ such changes. Pawlewicz's pruning step leaves $\Oh(Wk)$ candidate changes while preserving an optimum with this property~\cite{Pawlewicz26}.

For the optimum guaranteed by proximity, the net weight change lies between zero and the remaining capacity. Yet the sum of the absolute weight changes can be quadratic in $W$. For instance, $W-2$ changes of weight $+W$ and $W-2$ of weight $-(W-1)$ have net weight $W-2$. If the positive changes come first, the intermediate weight change reaches $W(W-2)$. Pawlewicz's dynamic program allows for intermediate weights of this order. Our algorithm first controls how many changes fall in each group of classes, then controls their signed total weight (\cref{fig:overview}).

\subparagraph*{Halving the number of changes.}
We set $b=\Theta(\log^4(2W))$ and repeatedly bisect the ordered list of classes to obtain a family of intervals. For every such interval, cardinality $e\leq b$ and attainable weight change $t$, we keep a set of $e$ changes of maximum profit gain at weight change $t$. These representatives are the \emph{canonical change sets}. They adapt the canonical subsets and profit-maximizing representatives of Chan~\cite[Lemmas~2.4--2.5 and full version, Appendix~A]{Chan26} to signed weight changes and a choice of at most one change per class.

We split the classes so that each canonical set has nearly the same number of changes in each half. An exchange argument replaces a given optimum by an equally profitable optimum assembled from canonical sets on disjoint intervals. This replacement is balanced by the split. Repeating the construction gives $z=\Oh(1+k/b)$ groups of active classes, called \emph{pools}. Some optimum has at most $b$ changes in every pool. A dynamic program records, for each pool and each total weight change, the best profit gain obtained by at most $b$ changes.

\subparagraph*{Balancing signed weights.}
The resulting $z$ tables have length $\Oh(bW)$. We need their $(\max,+)$-convolution only at total weight changes close to zero. Chan's weighted halvers apply to positive numbers~\cite[Section~3]{Chan26}. In a group containing both signs, a bound in terms of the sum of absolute weights can be much larger than the net weight.

We therefore combine and repartition small groups of tables in rounds (\cref{sec:balancing}). An intermediate \emph{unit} represents a group of sequences by a table on a bounded interval. Each finite entry is the value of an actual partial solution, recorded with its witness. Its value can fall below the best value attainable at that index. The invariant guarantees that for each desired finite output there is a globally optimal choice recoverable from the current tables.

In each round we form blocks of $q$ units and convolve the tables in each block. For every finite output we retain one tuple of input indices attaining it. We split the units into two equal parts so that, for every retained tuple, the two sums of indices differ by at most the discrepancy bound. We repeat the split with new blocks in each half. Once a group contains only $q$ units, we merge its tables and keep the interval justified by the balance bound.
For every fixed $\varepsilon>0$, this regrouping computes a central window of the convolution of $z$ sequences of radius $U$ in deterministic time $\Otilde(z^{1+\varepsilon}U^2)$, provided $z$ is a power of two and the window has radius at most $U$ (\cref{thm:window}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    box/.style={draw, rounded corners=2pt, align=center, font=\footnotesize, inner sep=4pt, minimum height=9mm},
    arr/.style={-{Stealth[length=2mm]}, thick}]
  \node[box] (inst) {items in\\ $m$ classes};
  \node[box, right=4mm of inst] (ref) {reference solution $\vg$,\\ $\Oh(Wk)$ candidates};
  \node[box, right=4mm of ref] (pools) {$z$ pools of\\ active classes};
  \node[box, right=4mm of pools] (seq) {$z$ sequences of\\ length $\Oh(b\wmax)$};
  \node[box, right=4mm of seq] (win) {window of their\\ convolution};
  \draw[arr] (inst) -- (ref);
  \draw[arr] (ref) -- (pools);
  \draw[arr] (pools) -- (seq);
  \draw[arr] (seq) -- (win);
  \node[font=\scriptsize, below=1mm of ref] {\cref{sec:prelim}};
  \node[font=\scriptsize, below=1mm of pools] {\cref{sec:halving}};
  \node[font=\scriptsize, below=1mm of seq] {\cref{sec:halving}};
  \node[font=\scriptsize, below=1mm of win] {\cref{sec:balancing}};
\end{tikzpicture}
\caption{From an MCKP instance to a convolution window (\cref{thm:main}). The bound of $b$ changes per pool holds for at least one optimum.}
\label{fig:overview}
\end{figure}

\subparagraph*{Deterministic balancing.}
Both steps use weighted set balancing. Given $h$ integer vectors $\va^{(1)},\ldots,\va^{(h)}$, we choose one sign per coordinate. For every input vector, the absolute value of its signed coordinate sum is at most $2\sqrt{\theta}$ times its Euclidean norm, where $\theta=\lceil\log_2(h+1)\rceil$ for $h\geq1$. This order of discrepancy is known even for real vectors~\cite[Theorem~1.2]{GhaffariG24}. Our implementation uses conditional expectations of even moments and keeps every intermediate calculation integral (\cref{sec:prelim}).

\subparagraph*{Faster computation using hash functions.}
To obtain \cref{thm:fast}, we also compute the representative sets of the first step by convolution. A hash function assigns classes to \emph{buckets}. When at most one change is chosen per bucket, the tables for two disjoint intervals of buckets combine by convolution. A family of hash functions from the expanders of Guruswami, Umans and Vadhan~\cite{GuruswamiUV09} ensures that, for every small set of changed classes, some function sends all but a small fraction to buckets containing no other changed class. We balance the canonical sets for all functions with one partition. For the function with few collisions, the exchange leaves the changes in those collisions in place. Indexing the tables by an upper bound on weight change makes their values nondecreasing and permits the use of fast monotone convolution algorithms (\cref{sec:fast}).

\subsection{Related Work}\label{sec:related}

\subparagraph*{Classical algorithms.}
Nauss~\cite{Nauss78} and Sinha and Zoltners~\cite{SinhaZ79} studied early formulations of MCKP. Ibaraki et al.~\cite{IbarakiHTI78} studied a variant that permits fractional choices. Kellerer, Pferschy and Pisinger~\cite[Chapter~11]{KellererPP04} and Szkaliczki~\cite{Szkaliczki25} give overviews of algorithms and applications. One application is pattern matching on weighted sequences~\cite{KociumakaPR19}.

The linear relaxation permits fractional combinations within each class. A greedy algorithm follows the upper convex hulls of the classes~\cite[Chapter~11]{KellererPP04}. Early algorithms are due to Sinha and Zoltners~\cite{SinhaZ79}, Glover and Klingman~\cite{GloverK79} and Zemel~\cite{Zemel80}. Glover and Klingman's algorithm runs in $\Oh(n\log n)$ time. Dyer~\cite{Dyer84} and Zemel~\cite{Zemel84} independently obtained $\Oh(n)$ time. An optimum of the relaxation can be chosen with at most one fractional class. Rounding that class to its lighter hull endpoint yields an integral reference solution.

Dudzi{\'n}ski and Walukiewicz~\cite{DudzinskiW87} treated exact algorithms for knapsack problems including MCKP. Pisinger~\cite{Pisinger95} combined dynamic programming with a search on a core of items, and Dyer, Riha and Walker~\cite{DyerRW95} combined it with branch-and-bound. Chandra, Hirschberg and Wong~\cite{ChandraHW76} gave approximation algorithms, and Lawler~\cite{Lawler79} gave a fully polynomial-time approximation scheme. Komusiewicz and Schestag~\cite{KomusiewiczS26} showed W[1]-hardness when the parameter is the number of classes and fixed-parameter tractability when it is the number of distinct weights plus the number of distinct profits.

\subparagraph*{Knapsack with small items.}
For ordinary knapsack problems, write $W$ and $P$ for the maximum item weight and profit. Pisinger~\cite{Pisinger99} solved \subsetsum in time $\Oh(nW)$ and \zoknapsack in time $\Oh(nWP)$. Bateni et al.~\cite{BateniHSS18} and Axiotis and Tzamos~\cite{AxiotisT19} gave algorithms whose running time is nearly linear in the capacity for small item weights. The latter algorithm takes $\Oh(cW)$ time after reading the input.

Proximity bounds in integer programming go back to Cook, Gerards, Schrijver and Tardos~\cite{CookGST86}. Eisenbrand and Weismantel~\cite{EisenbrandW20} used the Steinitz lemma~\cite{Steinitz13} to obtain capacity-independent running times. See also Jansen and Rohwedder~\cite{JansenR23}. For \zoknapsack, Polak, Rohwedder and W\k{e}grzycki~\cite{PolakRW21} combined proximity with concave $(\max,+)$-convolution to achieve $\Otilde(n+W^3)$. Chen, Lian, Mao and Zhang~\cite{ChenLMZ24} improved the bound to $\Otilde(n+W^{12/5})$. Jin~\cite{Jin24} and Bringmann~\cite{Bringmann24} independently obtained $\Otilde(n+W^2)$. Jin's algorithm is deterministic. For \bknapsack, Vaughn~\cite{Vaughn26} gave a deterministic algorithm taking $\Oh(n+W^2\log^3(W+2))$ arithmetic and comparison operations, where $n$ counts input records. Other algorithms use combinations of $n$, $W$ and $P$~\cite{BringmannC22,BringmannC23,BringmannDP24,HeX24}.

\subparagraph*{MCKP and convolution of many sequences.}
For MCKP, return to the within-class ranges $W$ and $P$. Pawlewicz~\cite{Pawlewicz26} also computes optimal values for the consecutive capacities $c,c+1,\ldots,c+W$ in $\Oh(n+W^4)$ time, and gives a profit-based algorithm taking $\Oh(n+P^4)$ for integral profits. Zhou~\cite{Zhou26a} uses structural properties of tropical polynomials. For instances with few items, he also obtains the randomized bound $\Otilde(nW\sqrt{\min\{n,W\}})$ after the class shift described in \cref{tab:results}.

Represent each class by a sequence whose value at weight $w$ is the largest profit of an item of that weight. Their $(\max,+)$-convolution gives the optimum for every \emph{exact} total weight. Taking a prefix maximum gives the optimum for a capacity. For $z$ sequences of length $N$, Zhou~\cite{Zhou26a} gives an all-entry algorithm with deterministic running time $\Oh(zN^3\log z)$ and one with randomized running time $\Otilde(zN^2\sqrt{\min\{z,N\}})$. A single prescribed entry can be computed in randomized time $\Otilde(zN+N^3\sqrt{\min\{z,N\}})$. Vaughn~\cite{Vaughn26} improves the latter bound to $\Otilde(zN+N^2\min\{z,N\})$. Pawlewicz~\cite{Pawlewicz26} discusses applications of consecutive convolution entries in deterministic network calculus.

On MCKP instances, Zhou's all-entry algorithm takes $\Otilde(n+mW^3)$ time. For $m\leq W$, one can keep a single most profitable item per weight in each class and cap the shifted capacity at $mW$. The usual class-by-class dynamic program then takes $\Oh(n+m^2W^2)$ time, which is $\Oh(n+mW^3)$ in this regime. For $m\geq W$, Pawlewicz's $\Oh(n+W^4)$ bound is at least as fast.

\subparagraph*{Fine-grained complexity and two-sequence convolution.}
The $(\min,+)$-convolution takes the minimum of $a_i+b_j$ over $i+j=t$. Negating the entries converts it to $(\max,+)$-convolution. The reductions of Cygan et al.~\cite{CyganMWW19} and K{\"u}nnemann, Paturi and Schneider~\cite{KunnemannPS17} give a conditional lower bound for \zoknapsack. A running time $\Oh((n+W)^{2-\delta})$ for a fixed $\delta>0$ would imply a truly subquadratic algorithm for $(\min,+)$-convolution~\cite{Jin24}. Recent preprints report such algorithms. Alman and Vassilevska Williams~\cite{AlmanVW26} give a truly subquadratic algorithm for \threesum and a truly subcubic algorithm for APSP on polynomially bounded integer inputs. The latter implies a truly subquadratic algorithm for integer $(\min,+)$-convolution via the matrix-product reduction of Bremner et al.~\cite{BremnerCDEHILPT14}. Chan et al.~\cite{ChanIMY26} give deterministic bounds for real inputs. Chen, Mao and Zhang~\cite[Lemma~5.1]{ChenMZ26} obtain deterministic convolution with witnesses in $\Otilde(N^{1.99985})$ time for integer sequences of length $N$, up to a factor polynomial in the input bit length. For polynomially bounded integer inputs, Zhou~\cite{Zhou26b} gives a randomized algorithm for \bknapsack with a fixed power saving over the quadratic dependence on $W$.

For monotone integer inputs of length $N$ with entries bounded by $\Oh(N)$, Chan and Lewenstein~\cite{ChanL15} gave a truly subquadratic algorithm. Chi et al.~\cite{ChiDXZ22} reduced the randomized time to $\Otilde(N^{3/2})$. Bringmann, D{\"u}rr and Polak~\cite{BringmannDP24} treated other bounds on the entries. Jin et al.~\cite{JinPSX26} matched the corresponding value bounds deterministically up to a subpolynomial factor in $N$. Gokaj et al.~\cite{GokajKST26} studied witness reporting for bounded monotone convolution in their work on Pareto sums.

\subparagraph*{Derandomization.}
Bringmann's $\Otilde(t)$-time algorithm for \subsetsum with target $t$ uses random partitions and colour-coding~\cite{Bringmann17,AlonYZ95}. Random partitions and permutations also appear in~\cite{BringmannDP24,HeX24,Vaughn26,Zhou26a}. Koiliaris and Xu~\cite{KoiliarisX19} achieved deterministic time $\Otilde(t\sqrt n)$. Chan~\cite{Chan26} obtained a deterministic near-linear algorithm by constructing a \emph{halver}, a partition such that every attainable sum has a representation split nearly evenly between the two parts. His construction uses canonical subsets and conditional expectations for set discrepancy~\cite{Spencer77,Raghavan88,Chazelle00,AlonS16}. It also derandomizes the reduction from \zoknapsack to $(\min,+)$-convolution~\cite[full version, Appendix~A]{Chan26}. Earlier parallel derandomizations using higher moments include those of Berger and Rompel~\cite{BergerR91} and Motwani, Naor and Naor~\cite{MotwaniNN94}. Ghaffari and Grunau~\cite{GhaffariG24} give a near-linear-work parallel algorithm for weighted set balancing.
\section{Preliminaries}\label{sec:prelim}

For integer indices $a\leq a'$, we write $[a,a']\coloneqq\{a,a+1,\ldots,a'\}$. For $a>a'$, this index set is empty.
For an integer $a \geq 1$, we define $[a] \coloneqq [1, a]$.
Vectors are written in bold.
For a vector $\vx \in \Z^d$, we denote its components by $x_1, \ldots, x_d$, its Euclidean norm by $\norm{\vx} \coloneqq (\sum_{i=1}^d x_i^2)^{1/2}$, and the scalar product of two vectors $\vx, \vy \in \Z^d$ by $\langle \vx, \vy \rangle \coloneqq \sum_{i=1}^{d} x_i y_i$.
All logarithms are to base~$2$.

We use the terminology of~\cite{KellererPP04} for \mckp (see \cref{def:mckp}).
A \emph{solution} is a vector $\vx = (x_1, \ldots, x_m)$ with $x_i \in N_i$ for all $i \in [m]$; that is, $x_i$ is the item that is selected from class $N_i$.
The weight and the profit of a solution are $w(\vx) \coloneqq \sum_{i=1}^m w_{i x_i}$ and $p(\vx) \coloneqq \sum_{i=1}^m p_{i x_i}$.
A solution $\vx$ is \emph{feasible} if $w(\vx) \leq c$, and it is \emph{optimal} if it has the largest profit among all feasible solutions.
Throughout the paper, we use the abbreviations
\[
  W \coloneqq \wmax, \qquad k \coloneqq \min\{m, 2W\}, \qquad \Lam \coloneqq \ceil{\log(2W)}.
\]
An instance is infeasible if and only if $\sum_{i=1}^m \min_{j \in N_i} w_{ij} > c$, which can be checked in time $\Oh(n)$.
If $W = 0$, then all items of a class have the same weight and it is optimal to select a most profitable item from every class.
Hence, we assume from now on that the instance is feasible and that $W \geq 1$, which implies $\Lam \geq 1$.

\subsection{Reference Solution and Changes}\label{sec:reference}

We obtain an integral \emph{reference solution} by rounding a greedy optimum of the linear relaxation~\cite{SinhaZ79,Dyer84,Zemel84}. Pawlewicz calls this selection the \emph{greedy anchor}~\cite{Pawlewicz26}.

\begin{restatable}[Reference solution; cf.~{\cite[Proposition~3]{Pawlewicz26}}]{lemma}{reflemma}\label{lem:reference}
Given a feasible instance of \mckp, we can compute in time $\Oh(n + W)$ a feasible solution $\vg$ that satisfies $p(\vx) \leq p(\vg)$ for every solution $\vx$ with $w(\vx) \leq w(\vg)$.
Moreover, we have $c - w(\vg) < W$, or the algorithm reports that $\vg$ is an optimal solution.
\end{restatable}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.15cm,y=0.95cm]
  \draw[-{Stealth[length=2mm]}] (-0.3,0) -- (7.0,0) node[below left] {\scriptsize weight};
  \draw[-{Stealth[length=2mm]}] (0,-0.3) -- (0,4.0) node[below left] {\scriptsize profit};
  \draw[line width=1pt] (0.7,0.4) -- (1.7,1.6) -- (3.7,2.6) -- (6.4,3.23);
  \foreach \x/\y in {0.7/0.4,1.7/1.6,3.7/2.6,6.4/3.23} {\fill (\x,\y) circle (2.2pt);}
  \foreach \x/\y in {2.7/1.9,5.5/2.9} {\fill[black!45] (\x,\y) circle (2.2pt);}
  \draw[fill=white] (4.6,2.2) circle (2.2pt);
  \node[font=\scriptsize] at (0.85,1.2) {$s_{i,1}$};
  \node[font=\scriptsize] at (2.5,2.35) {$s_{i,2}$};
  \node[font=\scriptsize] at (5.0,3.2) {$s_{i,3}$};
  \node[font=\scriptsize, below right] at (0.7,0.4) {$v_{i,0}$};
  \node[font=\scriptsize, below right] at (1.7,1.6) {$v_{i,1}$};
  \node[font=\scriptsize, above] at (3.7,2.68) {$v_{i,2} = g_i$};
  \node[font=\scriptsize, below right] at (6.4,3.23) {$v_{i,3}$};
\end{tikzpicture}
\caption{The items of a class $N_i$ as points in the plane. The black items are the vertices $v_{i,0}, \ldots, v_{i,3}$ of the upper convex hull, whose edges have the slopes $s_{i,1} > s_{i,2} > s_{i,3}$. The grey items lie below the hull, and the white item is dominated. If the greedy algorithm stops at a slope $\mu$ with $s_{i,2} > \mu > s_{i,3}$, then the reference solution selects $g_i = v_{i,2}$, which maximizes $p_{ij} - \mu \cdot w_{ij}$ in $N_i$.}
\label{fig:hull}
\end{figure}

\begin{proof}[Proof Sketch]
We first discard all dominated items, that is, all items for which the same class contains another item that is not heavier and not less profitable; of several identical items, we keep one.
For every class, we then consider the upper convex hull of the points $(w_{ij}, p_{ij})$, see \cref{fig:hull}; all its edges have positive slopes.
Starting with the lightest item of every class, we move along the edges of the hulls in non-increasing order of their slopes.
If the capacity suffices to traverse all edges, we end up with a most profitable item of every class, which is an optimal solution.
Otherwise, there is a slope $\mu > 0$ at which the capacity is exhausted: we traverse all edges with a slope larger than $\mu$ and, as long as the capacity permits, edges with slope $\mu$.
The resulting solution $\vg$ maximizes $p_{ij} - \mu \cdot w_{ij}$ within every class; this implies the first property.
The second property holds since at least one edge with slope $\mu$ could not be traversed and every edge increases the weight by at most $W$.
The slopes do not have to be sorted, since $\mu$ can be found by linear-time selection~\cite{BlumFPRT73}.
For completeness, we give a full proof in \cref{app:reference}.
\end{proof}

From now on, let $\vg$ be the reference solution of \cref{lem:reference}.
If the algorithm reports that $\vg$ is optimal, we are done.
Otherwise, we set
\[
  D \coloneqq c - w(\vg) \in [0, W-1].
\]
We describe all other solutions relative to the reference solution.

\begin{definition}[Changes]\label{def:changes}
A \emph{change} is a pair $(i, j)$ of a class $i \in [m]$ and an item $j \in N_i$ with $w_{ij} \neq w_{i g_i}$.
Its \emph{weight change} is $\delta(i,j) \coloneqq w_{ij} - w_{i g_i}$ and its \emph{profit change} is $\pi(i,j) \coloneqq p_{ij} - p_{i g_i}$.
A \emph{change set} is a set $Y$ of changes that contains at most one change of every class.
We define $\delta(Y) \coloneqq \sum_{(i,j) \in Y} \delta(i,j)$ and $\pi(Y) \coloneqq \sum_{(i,j) \in Y} \pi(i,j)$.
For a set $S \subseteq [m]$ of classes, $Y[S] \coloneqq \{(i,j) \in Y \mid i \in S\}$ denotes the restriction of $Y$ to $S$.
\end{definition}

Note that $1 \leq \abs{\delta(i,j)} \leq W$ for every change $(i,j)$.
\emph{Applying} a change set $Y$ to $\vg$ means replacing the item $g_i$ by the item $j$ for every $(i,j) \in Y$.
This yields a solution of weight $w(\vg) + \delta(Y)$ and profit $p(\vg) + \pi(Y)$, which is feasible if and only if $\delta(Y) \leq D$.
We call a change set $Y$ \emph{optimal} if it maximizes $\pi(Y)$ among all change sets with $\delta(Y) \leq D$.

\begin{observation}\label{obs:changes}
The following two statements hold.
\begin{enumerate}
\item\label{obs:nofreelunch} Every change set $Y$ with $\delta(Y) \leq 0$ satisfies $\pi(Y) \leq 0$.
\item\label{obs:represent} For every solution $\vx$ there is a change set $Y$ with $\delta(Y) = w(\vx) - w(\vg)$ and $\pi(Y) \geq p(\vx) - p(\vg)$.
In particular, applying an optimal change set to $\vg$ yields an optimal solution.
\end{enumerate}
\end{observation}

\begin{proof}
For the first statement, let $\vx$ be the solution that is obtained by applying $Y$ to $\vg$.
Then $w(\vx) \leq w(\vg)$, and \cref{lem:reference} implies $\pi(Y) = p(\vx) - p(\vg) \leq 0$.
For the second statement, let $Y \coloneqq \{(i, x_i) \mid i \in [m],\, w_{i x_i} \neq w_{i g_i}\}$.
Clearly, $\delta(Y) = w(\vx) - w(\vg)$.
Consider a class $i$ with $w_{i x_i} = w_{i g_i}$.
The solution that selects $x_i$ in class $i$ and coincides with $\vg$ in all other classes has the same weight as $\vg$.
Hence, $p_{i x_i} \leq p_{i g_i}$ by \cref{lem:reference}, and we obtain $\pi(Y) \geq p(\vx) - p(\vg)$.
\end{proof}

The next lemma states that few changes suffice.
It is due to Pawlewicz~\cite[Lemma~7]{Pawlewicz26}; see also~\cite[Lemma~14]{Vaughn26}.
The underlying argument goes back to Eisenbrand and Weismantel~\cite{EisenbrandW20} and was used for \zoknapsack in~\cite{PolakRW21}.
Since the proof is short and instructive, we include it.

\begin{lemma}[Few changes~\cite{Pawlewicz26}]\label{lem:few-changes}
There is an optimal change set $Y^\star$ with $\delta(Y^\star) \in [0, D]$ and $\abs{Y^\star} \leq \min\{m, 2W - 1\}$.
\end{lemma}

\begin{proof}
Let $Y^\star$ be an optimal change set with the smallest number of changes.
If $\delta(Y^\star) < 0$, then $\pi(Y^\star) \leq 0$ by \cref{obs:changes}, and the empty change set would be an optimal change set with fewer changes.
Thus, $\delta(Y^\star) \in [0, D]$.
Next, we show that no non-empty subset $Z \subseteq Y^\star$ satisfies $\delta(Z) = 0$.
Assume for the sake of contradiction that there is such a set $Z$.
Then $\pi(Z) \leq 0$ by \cref{obs:changes}.
Hence, the change set $Y^\star \setminus Z$ has the same weight change as $Y^\star$ and at least the same profit change, but fewer changes.
A contradiction.

Let $e \coloneqq \abs{Y^\star}$ and let $d_1, \ldots, d_e$ be the weight changes of the changes in $Y^\star$.
We arrange them in a sequence such that all prefix sums lie in $[-W+1, W]$.
Let $\psi_a$ denote the sum of the first $a$ elements of the sequence, in particular $\psi_0 = 0$.
If $\psi_a \leq 0$, we choose a positive number among the remaining ones as the next element.
Such a number exists, since otherwise the total sum would be smaller than $\psi_a \leq 0$.
In this case $\psi_{a+1} \in [\psi_a + 1, W]$.
If $\psi_a > 0$, we choose a negative number as the next element if there is one, which gives $\psi_{a+1} \in [1 - W, \psi_a - 1]$.
If $\psi_a > 0$ and all remaining numbers are positive, then all further prefix sums are larger than $\psi_a$ and at most $\psi_e = \delta(Y^\star) \leq W - 1$.
The prefix sums $\psi_0, \ldots, \psi_e$ are pairwise distinct, since two equal prefix sums would yield a non-empty subset of $Y^\star$ with weight change zero.
As the interval $[-W+1, W]$ contains only $2W$ integers, we obtain $e + 1 \leq 2W$.
Finally, $\abs{Y^\star} \leq m$ holds trivially.
\end{proof}

Next, we reduce the number of changes that have to be considered.
The following lemma is a slight variant of the pruning step of Pawlewicz~\cite[Lemma~8]{Pawlewicz26}; see also~\cite[Lemma~15]{Vaughn26}.

\begin{lemma}[Pruning~\cite{Pawlewicz26}]\label{lem:kernel}
In time $\Oh(n + W)$ we can compute a set $\calR$ of at most $2Wk$ changes such that there is an optimal change set $Y^\star \subseteq \calR$ with $\delta(Y^\star) \in [0, D]$ and $\abs{Y^\star} \leq k$.
\end{lemma}

\begin{proof}
For every class $i$ and every weight $a \neq w_{i g_i}$ that occurs in $N_i$, we fix one most profitable item $j \in N_i$ of weight $a$ and call the change $(i,j)$ a \emph{candidate}.
For $d \in [-W, W] \setminus \{0\}$, let $\calC_d$ be the set of all candidates with weight change $d$.
The set $\calC_d$ contains at most one change of every class, hence $\abs{\calC_d} \leq m$.
Let $\calR_d \subseteq \calC_d$ consist of the $k$ candidates with the largest profit change, where ties are broken arbitrarily; if $\abs{\calC_d} \leq k$, we set $\calR_d \coloneqq \calC_d$.
We define $\calR \coloneqq \bigcup_{d} \calR_d$.
Then $\abs{\calR} \leq 2Wk$.

To prove the existence of $Y^\star$, consider the optimal change sets $Y$ with $\delta(Y) \in [0, D]$ and $\abs{Y} \leq \min\{m, 2W-1\}$, which exist by \cref{lem:few-changes}.
Replacing a change of $Y$ by the candidate of the same class and the same weight change neither modifies $\delta(Y)$ nor decreases $\pi(Y)$.
Thus, there is such a set $Y$ that consists of candidates only, and among these sets we choose one that maximizes $\abs{Y \cap \calR}$.
Assume for the sake of contradiction that there is a change $(i,j) \in Y \setminus \calR$, and let $d \coloneqq \delta(i,j)$.
Then $\calR_d \neq \calC_d$, which implies $\abs{\calR_d} = k$ and $k = 2W$, because $\abs{\calC_d} \leq m$.
The changes in $\calR_d$ belong to $2W$ different classes, none of which is class $i$.
Since $Y$ changes at most $2W - 2$ classes other than $i$, there is a change $(i', j') \in \calR_d$ with $i' \notin \{i'' \mid (i'', j'') \in Y\}$.
We replace $(i,j)$ by $(i',j')$ in $Y$.
The result is again a change set with the same number of changes and the same weight change.
Its profit change is not smaller, as $\pi(i',j') \geq \pi(i,j)$ by the choice of $\calR_d$.
Hence, it is optimal as well, but it contains more changes of $\calR$ than $Y$.
A contradiction.
Therefore $Y \subseteq \calR$, and $\abs{Y} \leq k$.

It remains to bound the running time.
The preprocessing in the proof of \cref{lem:reference} sorts the items of every class by their weights before it discards any item, see \cref{app:reference}.
Using these sorted lists of the original classes, all candidates can be determined in time $\Oh(n)$ and can be distributed to the sets $\calC_d$ in time $\Oh(n + W)$.
Selecting the $k$ most profitable candidates of $\calC_d$ takes time $\Oh(\abs{\calC_d})$ by linear-time selection~\cite{BlumFPRT73}, which sums up to $\Oh(n)$.
\end{proof}

From now on, we fix the set $\calR$ of \cref{lem:kernel}, and \emph{all change sets that we consider are subsets of $\calR$}.
A class is \emph{active} if $\calR$ contains at least one of its changes.
Let $\calA \subseteq [m]$ be the set of active classes; clearly $\abs{\calA} \leq \abs{\calR} \leq 2Wk$.
For a set $S \subseteq \calA$, we denote by $\calR[S]$ the set of changes in $\calR$ that belong to classes in $S$.
The following statement summarizes the reduction; it is an immediate consequence of \cref{obs:changes,lem:kernel}.

\begin{corollary}\label{cor:reduced}
Let $\Pi^\star \coloneqq \max\{\pi(Y) \mid Y \subseteq \calR \text{ is a change set with } \delta(Y) \in [0, D]\}$.
Then $p(\vg) + \Pi^\star$ is the profit of an optimal solution.
Moreover, the maximum is attained by a change set with at most $k$ changes.
\end{corollary}

\subsection{\texorpdfstring{$(\max,+)$}{(max,+)}-Convolution}\label{sec:convolution}

A \emph{sequence} is a function $f \colon \Z \to \R \cup \{\ninf\}$ with only finitely many finite entries.
We say that $f$ has \emph{radius} $r \in \Z_{\geq 0}$ if $f(t) = \ninf$ for all $t \notin [-r, r]$. Our dynamic programs store such sequences as arrays of length $2r+1$. The input to \cref{cor:single-entry} is a list of finite index--value pairs for each sequence.
The \emph{$(\max,+)$-convolution} of two sequences $f$ and $f'$ is the sequence $f \mconv f'$ with
\[
  (f \mconv f')(t) \coloneqq \max_{t' \in \Z} \bigl( f(t') + f'(t - t') \bigr) .
\]
If $f$ and $f'$ have radii $r$ and $r'$, then $f \mconv f'$ has radius $r + r'$.
The operation $\mconv$ is commutative and associative.
A \emph{witness} of a finite entry $(f \mconv f')(t)$ is an index $t'$ that attains the maximum.
By enumerating all pairs of indices, all entries of $f \mconv f'$ and a witness for every finite entry can be computed in time $\Oh((r+1)(r'+1))$.
We refer to this as the naive algorithm.

\subsection{Deterministic Balancing}\label{sec:balancing-lemma}

For each row of a matrix, a signing of the columns splits its entries into two groups. Their sums differ by the signed row sum.
Ghaffari and Grunau~\cite[Theorem~1.2]{GhaffariG24} give a deterministic algorithm that simultaneously bounds the discrepancy of each real row by its Euclidean norm times $\Oh(\sqrt{\log h})$, where $h\geq 2$ is the number of rows.
For our integer rows, the following moment argument gives an explicit constant and bounds the bit lengths and number of arithmetic operations.

\begin{restatable}[Deterministic balancing]{lemma}{ballemma}\label{lem:balancing}
Let $\va^{(1)}, \ldots, \va^{(h)} \in \Z^d$ be vectors whose entries have absolute value at most $\Delta$, and let $\theta \geq 1$ be an integer with $2^\theta > h$.
Then there is a vector $\vsigma \in \{-1, 1\}^d$ such that
\[
  \abs{\langle \va^{(j)}, \vsigma \rangle} \leq 2 \sqrt{\theta} \cdot \norm{\va^{(j)}} \qquad \text{for all } j \in [h].
\]
If every vector is given by the list of its non-zero entries, $\nu$ denotes the total number of non-zero entries and $\log(d\Delta + 2) \leq 2\theta$, then such a vector $\vsigma$ can be computed deterministically with $\Oh(d + h + \nu \cdot \theta^2)$ arithmetic operations on integers of $\Oh(\theta \cdot \log(d \Delta + 2))$ bits.
Grouping the bits into blocks of length $\ceil{\log(d\Delta+2)}$ gives a running time of $\Oh(d+h+\nu\theta^4)$.
\end{restatable}

The existence of $\vsigma$ follows from the probabilistic method: for independent uniformly random signs, the $2\theta$-th moment of $\langle \va^{(j)}, \vsigma \rangle$ is at most $(\theta \cdot \norm{\va^{(j)}}^2)^\theta$, so that by Markov's inequality all $h$ bounds hold simultaneously with positive probability.
The method of conditional expectations~\cite{Spencer77,Raghavan88} turns this argument into an algorithm that fixes the signs one after another; working with moments instead of exponential functions (cf.~\cite{BergerR91,MotwaniNN94}) ensures that all computations can be carried out exactly with integers.
For set systems, that is, for vectors with entries in $\{0, 1\}$, a statement of this type is used by Chan~\cite[Lemma~2.3]{Chan26}, who refers to~\cite{Chazelle00}.
We prove \cref{lem:balancing} in \cref{app:balancing}.
\section{Halving the Number of Changes}\label{sec:halving}

By \cref{cor:reduced}, it remains to find a most profitable change set $Y \subseteq \calR$ with $\delta(Y) \in [0, D]$, and we know that there is such a change set with at most $k$ changes.
We partition the active classes into groups, which we call \emph{pools}. The partition preserves an optimal solution with at most
\[
  b \coloneqq 192 \Lam^4
\]
changes in every pool.
Vaughn~\cite{Vaughn26} obtains such a partition by assigning every class to a random pool.
We construct it deterministically by repeatedly halving the pools, following the approach of Chan~\cite{Chan26} for \subsetsum.

\begin{definition}[Pools and dyadic intervals]\label{def:pool}
A \emph{pool} is a set $Q \subseteq \calA$ of active classes.
We write $Q = \{i_1, \ldots, i_N\}$ with $i_1 < \cdots < i_N$ and call a set of the form $\{i_a, i_{a+1}, \ldots, i_{a'}\}$ an \emph{interval} of $Q$.
The family $\calJ(Q)$ of \emph{dyadic intervals} of $Q$ is defined recursively: the pool $Q$ itself is a dyadic interval, and for every dyadic interval $\{i_a, \ldots, i_{a'}\}$ with $a < a'$, its two \emph{halves} $\{i_a, \ldots, i_{a''}\}$ and $\{i_{a''+1}, \ldots, i_{a'}\}$ with $a'' \coloneqq \floor{(a + a')/2}$ are dyadic intervals as well.
\end{definition}

These intervals are precisely the nodes of the balanced binary tree formed by bisecting the ordered list of classes. Its root is $Q$ and its leaves are the singleton classes.
This tree has depth $\ceil{\log \abs{Q}}$, and the dyadic intervals of the same depth are pairwise disjoint.
In particular, every class of $Q$ is contained in at most $\ceil{\log \abs{Q}} + 1$ dyadic intervals, and $\abs{\calJ(Q)} < 2\abs{Q}$.

\begin{definition}[Canonical change sets]\label{def:canonical}
Let $Q$ be a non-empty pool, $J \in \calJ(Q)$, $e \in [\min\{b, \abs{J}\}]$ and $t \in [-eW, eW]$.
If there is a change set $Y \subseteq \calR[J]$ with $\abs{Y} = e$ and $\delta(Y) = t$, we fix one such change set of maximum profit change and call it the \emph{canonical change set} $Y_J^e(t)$.
\end{definition}

Chan~\cite[Lemmas~2.4--2.5 and Appendix~A of the full version]{Chan26} uses canonical subsets and an exchange argument to construct a balanced partition, including a version that maximizes profit for 0-1 Knapsack.
Here each representative respects the class constraints and has a prescribed, possibly negative, weight change. The following dynamic program computes these representatives.

\begin{lemma}\label{lem:canonical}
Let $Q$ be a non-empty pool and $H \coloneqq \ceil{\log \abs{Q}}$.
There are at most $2 \abs{Q} \cdot b \cdot (2bW + 1)$ canonical change sets of $Q$, and all of them can be computed in time $\Oh(\abs{\calR[Q]} \cdot b^2 \cdot W \cdot (H + 1))$.
\end{lemma}

\begin{proof}
The bound on the number of canonical change sets follows from $\abs{\calJ(Q)} < 2\abs{Q}$, since there are at most $b$ choices for $e$ and at most $2bW + 1$ choices for $t$.

Consider a fixed dyadic interval $J = \{i_1, \ldots, i_\eta\}$ with $i_1 < \cdots < i_\eta$.
For $a \in [0, \eta]$, $e \in [0, \min\{b, \eta\}]$ and $t \in [-eW, eW]$, let $E_a(e, t)$ be the maximum of $\pi(Y)$ over all change sets $Y \subseteq \calR[\{i_1, \ldots, i_a\}]$ with $\abs{Y} = e$ and $\delta(Y) = t$, where the maximum over the empty set is $\ninf$.
Then $E_0(0, 0) = 0$, all other entries of $E_0$ are $\ninf$, and for $a \geq 1$ we have
\[
  E_a(e, t) = \max \Bigl\{ E_{a-1}(e, t),\ \max_{(i_a, j) \in \calR} \bigl( E_{a-1}(e - 1, t - \delta(i_a, j)) + \pi(i_a, j) \bigr) \Bigr\} ,
\]
where entries outside of the specified range are $\ninf$.
The first term corresponds to change sets that do not change class $i_a$, the second term to those that contain the change $(i_a, j)$.
Each table has at most $(b+1)(2bW+1)$ entries, hence the table $E_a$ can be computed from $E_{a-1}$ in time $\Oh((1 + \abs{\calR[\{i_a\}]}) \cdot b^2 W)$.
Since every active class has at least one change in $\calR$, all tables for $J$ are computed in time $\Oh(\abs{\calR[J]} \cdot b^2 W)$.
For every entry, we additionally store which term attains the maximum.
Then, for every finite entry $E_\eta(e, t)$ with $e \geq 1$, a change set attaining it is obtained in time $\Oh(\eta)$ by tracing back through the tables; this is the canonical change set $Y_J^e(t)$.
Since there are at most $b(2bW+1)$ canonical change sets for $J$, this takes time $\Oh(\abs{J} \cdot b^2 W)$ in total.

Finally, every class of $Q$ is contained in at most $H + 1$ dyadic intervals.
Therefore $\sum_{J \in \calJ(Q)} \abs{\calR[J]} \leq (H+1) \cdot \abs{\calR[Q]}$, which yields the claimed running time.
\end{proof}

The next lemma is the core of this section.
It shows how to split a pool into two pools such that the number of changes is roughly halved.
Since we do not know an optimal change set, the statement is formulated for \emph{all} change sets: every change set $Y$ can be exchanged for a change set $\hat{Y}$ that is at least as good and whose changes are split almost evenly.

\begin{lemma}[Halving a pool]\label{lem:halve-pool}
Let $Q$ be a pool with $\abs{Q} \geq 2$, let $H \coloneqq \ceil{\log \abs{Q}}$, and let $\theta \geq 1$ be an integer such that $2^\theta$ is larger than the number of canonical change sets of $Q$.
In time $\Oh(\abs{\calR[Q]} \cdot b^3 \cdot W \cdot \theta^4)$ we can compute a partition of $Q$ into two pools $Q'$ and $Q''$ with the following property.
For every real number $s \geq b$ and every change set $Y$ with $\abs{Y[Q]} \leq s$, there is a change set $\hat{Y}$ such that
\begin{enumerate}
\item\label{halve:outside} $\hat{Y}[\calA \setminus Q] = Y[\calA \setminus Q]$,
\item\label{halve:same} $\delta(\hat{Y}) = \delta(Y)$, $\pi(\hat{Y}) \geq \pi(Y)$ and $\abs{\hat{Y}[Q]} = \abs{Y[Q]}$, and
\item\label{halve:balanced} $\max\{\abs{\hat{Y}[Q']}, \abs{\hat{Y}[Q'']}\} \leq \bigl(\tfrac{1}{2} + \sqrt{2\theta H/b}\bigr) \cdot s$.
\end{enumerate}
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.62cm,y=0.5cm]
  \foreach \i in {1,...,16} {
    \draw (\i-1,0) rectangle (\i-0.15,0.85);
  }
  \foreach \i in {2,3,4,6,11,14,15} {
    \fill[black!75] (\i-1,0) rectangle (\i-0.15,0.85);
  }
  \node[font=\scriptsize, anchor=east] at (-0.3,0.42) {classes of $Q$};
  \draw[black!45, line width=0.7pt] (0,4.6) -- (15.85,4.6);
  \draw[black!45, line width=0.7pt] (0,3.6) -- (7.85,3.6);
  \draw[black!45, line width=0.7pt] (8,3.6) -- (15.85,3.6);
  \draw[black!45, line width=0.7pt] (0,2.6) -- (3.85,2.6);
  \draw[line width=2pt] (4,2.6) -- (7.85,2.6);
  \draw[line width=2pt] (8,2.6) -- (11.85,2.6);
  \draw[line width=2pt] (12,2.6) -- (15.85,2.6);
  \draw[line width=2pt] (0,1.6) -- (1.85,1.6);
  \draw[line width=2pt] (2,1.6) -- (3.85,1.6);
  \node[font=\scriptsize, anchor=east] at (-0.3,4.6) {depth $0$};
  \node[font=\scriptsize, anchor=east] at (-0.3,3.6) {depth $1$};
  \node[font=\scriptsize, anchor=east] at (-0.3,2.6) {depth $2$};
  \node[font=\scriptsize, anchor=east] at (-0.3,1.6) {depth $3$};
  \foreach \i/\s in {1/+,2/-,3/+,4/-,5/-,6/+,7/+,8/-,9/+,10/-,11/-,12/+,13/-,14/+,15/-,16/+} {
    \node[font=\scriptsize] at (\i-0.575,-0.55) {$\s$};
  }
  \node[font=\scriptsize, anchor=east] at (-0.3,-0.55) {signs $\vsigma$};
\end{tikzpicture}
\caption{The proof of \cref{lem:halve-pool} for a pool with $16$ classes and $b = 2$. The dark classes are changed by $Y$. A dyadic interval is split (thin grey lines) if it contains more than $b$ changes of $Y$; the remaining intervals (thick black lines) are the pieces. On every piece, $Y$ is replaced by a canonical change set. The classes with sign $+$ form $Q'$, the others form $Q''$; the signs split every canonical change set almost evenly.}
\label{fig:pieces}
\end{figure}

\begin{proof}
We first compute all canonical change sets of $Q$ with \cref{lem:canonical}.
With every canonical change set $Y_J^e(t)$ we associate the vector $\va \in \{0,1\}^Q$ that has an entry $1$ for exactly those classes that are changed by $Y_J^e(t)$.
This vector has $e$ non-zero entries and Euclidean norm $\sqrt{e}$.
We apply \cref{lem:balancing} to all these vectors and obtain a sign vector $\vsigma \in \{-1, 1\}^Q$ such that
\begin{equation}\label{eq:canonical-balanced}
  \Bigl\lvert \sum\nolimits_{(i,j) \in Y_J^e(t)} \sigma_i \Bigr\rvert \leq 2\sqrt{\theta \cdot e}
  \qquad \text{for every canonical change set } Y_J^e(t).
\end{equation}
We define $Q' \coloneqq \{i \in Q \mid \sigma_i = 1\}$ and $Q'' \coloneqq \{i \in Q \mid \sigma_i = -1\}$.

\proofsubparagraph{Exchange argument.}
Let $s \geq b$ and let $Y$ be a change set with $\abs{Y[Q]} \leq s$.
We partition $Q$ into dyadic intervals, each of which contains at most $b$ changes of $Y$; see \cref{fig:pieces}.
To this end, we start with the dyadic interval $Q$.
Whenever we consider a dyadic interval $J$ with $\abs{Y[J]} > b$, we \emph{split} it, that is, we consider its two halves instead; note that $J$ consists of at least two classes in this case.
Otherwise, $J$ becomes a \emph{piece}.
Let $\calB$ be the resulting set of pieces.

The pieces are pairwise disjoint and their union is $Q$.
For every piece $J \in \calB$, let $e_J \coloneqq \abs{Y[J]} \leq \min\{b, \abs{J}\}$ and $t_J \coloneqq \delta(Y[J]) \in [-e_J W, e_J W]$.
If $e_J \geq 1$, then $Y[J] \subseteq \calR[J]$ is a change set with exactly $e_J$ changes and weight change $t_J$.
Hence, the canonical change set $\hat{Y}_J \coloneqq Y_J^{e_J}(t_J)$ exists and satisfies $\pi(\hat{Y}_J) \geq \pi(Y[J])$.
If $e_J = 0$, we set $\hat{Y}_J \coloneqq \emptyset$.
We define
\[
  \hat{Y} \coloneqq Y[\calA \setminus Q] \cup \bigcup\nolimits_{J \in \calB} \hat{Y}_J .
\]
This is a change set, since the pieces are pairwise disjoint and $\hat{Y}_J$ only changes classes of $J$.
Property~\ref{halve:outside} holds by construction.
Property~\ref{halve:same} holds, because $\delta(\hat{Y}_J) = \delta(Y[J])$, $\pi(\hat{Y}_J) \geq \pi(Y[J])$ and $\abs{\hat{Y}_J} = \abs{Y[J]}$ for every piece $J$.

\proofsubparagraph{Number of pieces.}
The dyadic intervals that are split have depth at most $H - 1$.
The split intervals of the same depth are pairwise disjoint and each of them contains more than $b$ of the at most $s$ changes of $Y[Q]$.
Thus, fewer than $s/b$ intervals of each depth are split, and fewer than $Hs/b$ intervals are split in total.
As the pieces are the leaves of a binary tree whose inner nodes are the split intervals, we obtain $\abs{\calB} \leq Hs/b + 1 \leq 2Hs/b$, where the last inequality uses $s \geq b$ and $H \geq 1$.

\proofsubparagraph{Balance.}
Consider a piece $J$ with $e_J \geq 1$.
The numbers $\abs{\hat{Y}_J[Q']}$ and $\abs{\hat{Y}_J[Q'']}$ sum up to $e_J$, and by~\eqref{eq:canonical-balanced} they differ by at most $2\sqrt{\theta \cdot e_J}$.
Hence, both are at most $e_J/2 + \sqrt{\theta \cdot e_J}$.
Summing over all pieces and applying the Cauchy--Schwarz inequality, we obtain
\begin{align*}
  \abs{\hat{Y}[Q']} \leq \sum_{J \in \calB} \Bigl( \frac{e_J}{2} + \sqrt{\theta \cdot e_J} \Bigr)
  &\leq \frac{s}{2} + \sqrt{\theta \cdot \abs{\calB} \cdot \sum\nolimits_{J \in \calB} e_J} \\
  &\leq \frac{s}{2} + \sqrt{\theta \cdot \frac{2Hs}{b} \cdot s} = \Bigl( \frac{1}{2} + \sqrt{\frac{2\theta H}{b}} \Bigr) \cdot s,
\end{align*}
and the same bound holds for $\abs{\hat{Y}[Q'']}$.
This proves Property~\ref{halve:balanced}.

\proofsubparagraph{Running time.}
Every class of $Q$ is active and therefore gives rise to at least one canonical change set.
Thus $2^\theta > \abs{Q}$, which implies $H \leq \theta$, and \cref{lem:canonical} takes time $\Oh(\abs{\calR[Q]} \cdot b^2 W \theta)$.
The vectors passed to \cref{lem:balancing} are non-zero and have dimension $d = \abs{Q}$, entries in $\{0,1\}$ and at most $2 \abs{Q} \cdot b \cdot (2bW+1) \cdot b$ non-zero entries in total.
Since $\log(\abs{Q}+2)\leq 1+\log\abs{Q}\leq 2\theta$, the algorithmic part of \cref{lem:balancing} applies.
Hence, the vector $\vsigma$ is computed in time $\Oh(\abs{Q} \cdot b^3 W \theta^4)$.
\end{proof}

We now apply \cref{lem:halve-pool} repeatedly, starting with the pool $\calA$ of all active classes.

\begin{lemma}[Pools]\label{lem:pools}
In time $\Oh(W^2 \cdot k \cdot b^3 \cdot \Lam^5)$ we can compute pairwise disjoint pools $Q_1, \ldots, Q_z$ with $Q_1 \cup \cdots \cup Q_z = \calA$, some of which may be empty, where $z$ is a power of two with $z \leq \max\{1, 6k/b\}$ and $z = 1$ if $k \leq b$, such that the following holds.
For every change set $Y$ with $\abs{Y} \leq k$ there is a change set $\hat{Y}$ with $\delta(\hat{Y}) = \delta(Y)$, $\pi(\hat{Y}) \geq \pi(Y)$ and $\abs{\hat{Y}[Q_l]} \leq b$ for all $l \in [z]$.
\end{lemma}

\begin{proof}
If $k \leq b$, the statement holds with $z = 1$ and $Q_1 = \calA$.
Hence, assume $k > b$, which implies $b < 2W$ and $\Lam \geq 2$.
We define $s_0 \coloneqq k$ and $s_{j+1} \coloneqq (\frac{1}{2} + \frac{1}{2\Lam}) \cdot s_j$ for $j \geq 0$, and we let $\zeta$ be the smallest index with $s_\zeta \leq b$; it exists because the numbers $s_j$ decrease geometrically.
Starting with the list $\mathcal{Q}_0$ that consists of the single pool $\calA$, we construct lists $\mathcal{Q}_1, \ldots, \mathcal{Q}_\zeta$ of pairwise disjoint pools whose union is $\calA$.
The list $\mathcal{Q}_{j+1}$ is obtained from $\mathcal{Q}_j$ by replacing every pool $Q$ in $\mathcal{Q}_j$ with $\abs{Q} \geq 2$ by the two pools $Q'$ and $Q''$ of \cref{lem:halve-pool}, where we use $\theta \coloneqq 5\Lam + 2$; a pool $Q$ with $\abs{Q} \leq 1$ is replaced by $Q$ and the empty pool.
Then $\mathcal{Q}_j$ consists of $2^j$ pools, and we output the $z \coloneqq 2^\zeta$ pools of $\mathcal{Q}_\zeta$.

\proofsubparagraph{Parameters.}
Every pool $Q$ satisfies $\abs{Q} \leq \abs{\calA} \leq 2Wk \leq 4W^2$.
By \cref{lem:canonical} and $b < 2W$, the number of canonical change sets of $Q$ is at most $2 \cdot 4W^2 \cdot b \cdot (2bW + 1) \leq 24 b^2 W^3 < 96 W^5 < 4 \cdot (2W)^5 \leq 2^{5\Lam + 2} = 2^\theta$.
Thus, $\theta$ is a valid choice for \cref{lem:halve-pool}.
Furthermore, $H = \ceil{\log \abs{Q}} \leq \ceil{2 \log(2W)} \leq 2\Lam$ and $\theta \leq 6\Lam$.
By the choice of $b$, we obtain
\begin{equation}\label{eq:eta}
  \sqrt{2\theta H/b} \leq \sqrt{24 \Lam^2 / (192 \Lam^4)} \leq \frac{1}{2\Lam} .
\end{equation}

\proofsubparagraph{Correctness.}
We show by induction on $j \in [0, \zeta]$ that for every change set $Y$ with $\abs{Y} \leq k$ there is a change set $\hat{Y}$ with $\delta(\hat{Y}) = \delta(Y)$, $\pi(\hat{Y}) \geq \pi(Y)$ and $\abs{\hat{Y}[Q]} \leq s_j$ for all pools $Q$ in $\mathcal{Q}_j$.
For $j = \zeta$, this is the claim of the lemma.
For $j = 0$, we can choose $\hat{Y} = Y$.
Now let $j < \zeta$ and let $\hat{Y}$ be the change set for $j$.
Note that $s_j > b$.
We go through the pools $Q$ in $\mathcal{Q}_j$ with $\abs{Q} \geq 2$ one after another and replace $\hat{Y}$ by the change set that \cref{lem:halve-pool} provides for $Q$, $s = s_j$ and the current set $\hat{Y}$.
By Properties~\ref{halve:outside} and~\ref{halve:same}, such a replacement modifies the change set only within $Q$; it neither modifies its weight change nor decreases its profit change, and the number of changes in $Q$ stays the same.
By Property~\ref{halve:balanced} and~\eqref{eq:eta}, the new change set has at most $(\frac{1}{2} + \frac{1}{2\Lam}) \cdot s_j = s_{j+1}$ changes in each of the two pools $Q'$ and $Q''$, and this is not affected by the later replacements.
A pool $Q$ in $\mathcal{Q}_j$ with $\abs{Q} \leq 1$ contains at most one change, and $1 \leq b/2 < s_{j+1}$.
Hence, the final change set has the desired properties for $j+1$.

\proofsubparagraph{Number of pools.}
We have $s_j = k \cdot 2^{-j} (1 + 1/\Lam)^j \leq k \cdot 2^{-j} \cdot \mathrm{e}^{j/\Lam}$, where $\mathrm{e}$ denotes Euler's number.
Let $j_0 \coloneqq \ceil{\log(\mathrm{e} k/b)}$.
Then $1 \leq j_0 \leq \log(2\mathrm{e}k/b) \leq \log(4\mathrm{e}W/b) \leq \log(2W) \leq \Lam$, where we used $b \geq 2\mathrm{e}$.
Consequently, $s_{j_0} \leq k \cdot 2^{-j_0} \cdot \mathrm{e} \leq b$, which shows $\zeta \leq j_0 \leq \Lam$ and $z = 2^\zeta \leq 2^{j_0} < 2\mathrm{e}k/b < 6k/b$.

\proofsubparagraph{Running time.}
The pools of $\mathcal{Q}_j$ are pairwise disjoint.
By \cref{lem:halve-pool} and $\theta \leq 6\Lam$, computing $\mathcal{Q}_{j+1}$ from $\mathcal{Q}_j$ takes time $\Oh(\abs{\calR} \cdot b^3 \cdot W \cdot \Lam^4) = \Oh(W^2 k \cdot b^3 \Lam^4)$.
The claim follows since there are $\zeta \leq \Lam$ iterations.
\end{proof}

\cref{lem:pools} allows us to summarize every pool by a single sequence.

\begin{definition}[Sequence of a pool]\label{def:pool-sequence}
Let $Q_1, \ldots, Q_z$ be the pools of \cref{lem:pools}.
For $l \in [z]$, the \emph{sequence of the pool $Q_l$} is the sequence $f_l$ with
\[
  f_l(t) \coloneqq \max \{ \pi(Y) \mid Y \subseteq \calR[Q_l] \text{ is a change set with } \abs{Y} \leq b \text{ and } \delta(Y) = t \} ,
\]
where the maximum over the empty set is $\ninf$.
It has radius $U \coloneqq bW$.
For an empty pool, we have $f_l(0) = 0$, and all other entries are $\ninf$.
\end{definition}

\begin{lemma}\label{lem:pool-sequences}
The sequences $f_1, \ldots, f_z$ can be computed in time $\Oh(W^2 \cdot k \cdot b^2)$, together with a change set attaining $f_l(t)$ for every finite entry.
Moreover, $\Pi^\star = \max_{t \in [0, D]} (f_1 \mconv \cdots \mconv f_z)(t)$.
\end{lemma}

\begin{proof}
For a non-empty pool $Q_l$, we compute the tables $E_0, \ldots, E_\eta$ from the proof of \cref{lem:canonical} for $J = Q_l$ and $\eta = \abs{Q_l}$.
Then $f_l(t) = \max_{e} E_\eta(e, t)$, and a change set attaining $f_l(t)$ is obtained by tracing back through the tables.
This takes time $\Oh(\abs{\calR[Q_l]} \cdot b^2 W)$ for the pool $Q_l$ and time $\Oh(\abs{\calR} \cdot b^2 W) = \Oh(W^2 k \cdot b^2)$ in total; the sequences of the empty pools are written down in time $\Oh(zU)$, which is dominated by this bound because $zU \leq \max\{bW, 6kW\}$.

Let $F \coloneqq f_1 \mconv \cdots \mconv f_z$.
For every $t \in [0, D]$ with $F(t) > \ninf$, there are indices $t_1, \ldots, t_z$ with $\sum_{l} t_l = t$ and $F(t) = \sum_{l} f_l(t_l)$.
The union of change sets attaining $f_1(t_1), \ldots, f_z(t_z)$ is a change set, because the pools are pairwise disjoint.
It has weight change $t$ and profit change $F(t)$, which shows $F(t) \leq \Pi^\star$.
Conversely, by \cref{cor:reduced} there is a change set $Y^\star$ with $\abs{Y^\star} \leq k$, $t^\star \coloneqq \delta(Y^\star) \in [0, D]$ and $\pi(Y^\star) = \Pi^\star$.
Let $\hat{Y}$ be the change set that \cref{lem:pools} provides for $Y^\star$.
Since $\abs{\hat{Y}[Q_l]} \leq b$, we have $f_l(\delta(\hat{Y}[Q_l])) \geq \pi(\hat{Y}[Q_l])$ for every $l \in [z]$, and therefore
\[
  F(t^\star) \geq \sum_{l=1}^{z} f_l\bigl(\delta(\hat{Y}[Q_l])\bigr) \geq \pi(\hat{Y}) \geq \pi(Y^\star) = \Pi^\star . \qedhere
\]
\end{proof}

If $z = 1$, we can read off $\Pi^\star$ and an optimal change set directly from the sequence $f_1$.
For $z\geq 2$, it remains to compute the entries $0, \ldots, D$ of the convolution of $z \leq 6k/b$ sequences of radius $U = bW$.
The naive approach of convolving the sequences one after another takes time $\Oh(z^2 U^2) = \Oh(k^2 W^2)$, because the intermediate results have radius up to $zU$.
In the next section, we show how to avoid this.
\section{Balancing the Weight}\label{sec:balancing}

In this section, we consider the following problem, which is independent of \mckp.
We are given sequences $f_1, \ldots, f_z$ of radius $U \geq 1$, where $z \geq 2$ is a power of two, and an integer $D \in [0, U]$.
The task is to compute the entries $F(t)$ of the convolution
\[
  F \coloneqq f_1 \mconv \cdots \mconv f_z
\]
for all $t \in [-D, D]$.
Throughout this section, $n$ counts the entries in a list of groups of sequences.

An \emph{assignment} is a vector $\vtau = (\tau_1, \ldots, \tau_z) \in \Z^z$; it selects the entry $f_l(\tau_l)$ of the $l$-th sequence.
For a set $S \subseteq [z]$, we define
\[
  \tau(S) \coloneqq \sum_{l \in S} \tau_l \qquad \text{and} \qquad f(\vtau, S) \coloneqq \sum_{l \in S} f_l(\tau_l) .
\]
We call $\vtau$ \emph{finite} if $f(\vtau, [z]) > \ninf$.
With this notation, $F(t)$ is the maximum of $f(\vtau, [z])$ over all assignments $\vtau$ with $\tau([z]) = t$.
If we knew an assignment $\vtau^\star$ that attains $F(t)$, we could arrange the sequences in a balanced binary tree such that $\abs{\tau^\star(S)}$ is small for the set $S$ of sequences below any node of the tree; it would then suffice to compute the convolution of the sequences below every node on a small window.
We construct the groups without knowing an optimal assignment. A group of sequences, its truncated table and the witnesses for its finite entries together form a \emph{unit}.

\begin{definition}[Units]\label{def:unit}
A \emph{unit} $u$ consists of a set $S_u \subseteq [z]$, a radius $r_u \in \Z_{\geq 0}$ and a sequence $h_u$ of radius $r_u$ such that for every finite entry $h_u(t)$ a \emph{witness} is stored, that is, indices $(\tau_l)_{l \in S_u}$ with $\sum_{l \in S_u} \tau_l = t$ and $\sum_{l \in S_u} f_l(\tau_l) = h_u(t)$.
An assignment $\vtau$ is \emph{compatible} with the unit $u$ if
\[
  \abs{\tau(S_u)} \leq r_u \qquad \text{and} \qquad h_u(\tau(S_u)) \geq f(\vtau, S_u) .
\]
\end{definition}

Every finite entry of $h_u$ is attainable. Thus $h_u(t)$ is a lower bound on the full convolution at $t$, and truncation in an earlier step may make the inequality strict even inside $[-r_u,r_u]$.
An assignment $\vtau$ is compatible with $u$ if the table stores a partial solution on $S_u$ with the same total index as $\vtau$ and at least the same value.
Every sequence $f_l$ forms a unit with $S_u = \{l\}$, $r_u = U$ and $h_u = f_l$; we call these $z$ units the \emph{initial units}.
Every finite assignment is compatible with all initial units.
Witnesses are stored implicitly: for an initial unit, the witness of the entry $h_u(t) = f_l(t)$ is the index $t$ itself, and all other units are created by the operation \textsc{Combine} defined below, which represents the witness of an entry by pointers to entries of smaller units.
Hence, witnesses are never written down explicitly, except for the entries that are output at the very end.

\begin{definition}[Faithful partitions]\label{def:faithful}
A set $\calU$ of units is a \emph{partition} if the sets $S_u$ with $u \in \calU$ form a partition of $[z]$.
A partition $\calU$ is \emph{faithful} if for every finite assignment $\vtau$ with $\abs{\tau([z])} \leq D$ there is a finite assignment $\hat{\vtau}$ with $\hat{\tau}([z]) = \tau([z])$ and $f(\hat{\vtau}, [z]) \geq f(\vtau, [z])$ that is compatible with every unit of $\calU$.
\end{definition}

Equivalently, for each attainable index in $[-D,D]$, some optimal assignment is compatible with every unit in the partition. The initial units have this property.
Our algorithm transforms it step by step into faithful partitions that consist of fewer and larger units, until a single unit is left.
The basic operation is to combine several units into one.

\begin{definition}[Combining units]\label{def:combine}
Let $u_1, \ldots, u_s$ be units with pairwise disjoint sets $S_{u_1}, \ldots, S_{u_s}$ and let $r \in \Z_{\geq 0}$.
The unit $u = \textsc{Combine}(u_1, \ldots, u_s; r)$ has the set $S_u \coloneqq S_{u_1} \cup \cdots \cup S_{u_s}$, the radius $r_u \coloneqq \min\{r, r_{u_1} + \cdots + r_{u_s}\}$, and the sequence $h_u$ that coincides with $h_{u_1} \mconv \cdots \mconv h_{u_s}$ on $[-r_u, r_u]$ and is $\ninf$ elsewhere.
For each finite entry $h_u(t)$, the \emph{child witness indices} $\kappa_1, \ldots, \kappa_s$ form a maximizing tuple represented by the stored pointers. These indices satisfy $\sum_{c=1}^{s} \kappa_c = t$ and $\sum_{c=1}^{s} h_{u_c}(\kappa_c) = h_u(t)$.
The witness of $h_u(t)$ is obtained by concatenating the witnesses of $h_{u_1}(\kappa_1), \ldots, h_{u_s}(\kappa_s)$.
\end{definition}

\begin{lemma}\label{lem:combine}
Let $u_1, \ldots, u_s$ be units with pairwise disjoint sets and radii at most $r' \geq 1$, and let $r \in \Z_{\geq 0}$.
\begin{enumerate}
\item\label{combine:time} The unit $u = \textsc{Combine}(u_1, \ldots, u_s; r)$ can be computed in time $\Oh(s^2 r'^2)$ with the naive algorithm for $(\max,+)$-convolution. Afterwards, the child witness indices of each finite entry can be reported in time $\Oh(s)$.
\item\label{combine:compatible} If a finite assignment $\vtau$ is compatible with $u_1, \ldots, u_s$ and satisfies $\abs{\tau(S_u)} \leq r$, then $\vtau$ is compatible with $u$.
\end{enumerate}
\end{lemma}

\begin{proof}
We compute the sequences $h_{u_1} \mconv \cdots \mconv h_{u_c}$ for $c = 2, \ldots, s$ one after another.
The $c$-th sequence is the convolution of a sequence of radius at most $(c-1) r'$ and a sequence of radius at most $r'$, which takes time $\Oh(c \cdot r'^2)$ including the witnesses.
This sums up to $\Oh(s^2 r'^2)$.
The child witness indices of an entry are obtained by following the witnesses of the convolutions for $c = s, s-1, \ldots, 2$.

For the second statement, note that $\abs{\tau(S_u)} \leq \sum_{c} \abs{\tau(S_{u_c})} \leq \sum_{c} r_{u_c}$.
Hence $\abs{\tau(S_u)} \leq r_u$, and by the definition of the convolution and the compatibility of $\vtau$ with $u_1, \ldots, u_s$,
\[
  h_u(\tau(S_u)) \geq \sum_{c=1}^{s} h_{u_c}(\tau(S_{u_c})) \geq \sum_{c=1}^{s} f(\vtau, S_{u_c}) = f(\vtau, S_u) . \qedhere
\]
\end{proof}

\subsection{Halving a List of Units}\label{sec:halve-units}

The next lemma is the counterpart of \cref{lem:halve-pool}.
It splits a list of units into two halves such that the total index selected by an assignment is split almost evenly.
The canonical solutions that we balance are the witnesses of small \emph{blocks} of units.
\cref{fig:regroup} illustrates the construction.

\begin{lemma}[Halving a list of units]\label{lem:halve-units}
Let $q \geq 2$ be a power of two, and let $u_1, \ldots, u_n$ be units with pairwise disjoint sets and radii at most $r \geq 1$, where $n$ is a multiple of $q$ and $qr \leq zU$.
Let $S \coloneqq S_{u_1} \cup \cdots \cup S_{u_n}$, let $\theta \geq 1$ be an integer with $2^\theta > 2qr + 1$, and let $\xi \coloneqq \floor{2r \sqrt{2\theta q}}$.
In time $\Oh\bigl(\tfrac{n}{q} \cdot (q^2 r^2 + q^2 r \theta^4)\bigr)$ we can compute a partition of $\{u_1, \ldots, u_n\}$ into two sets $\calU'$ and $\calU''$ of $n/2$ units each with the following property, where $S'$ and $S''$ denote the union of the sets $S_u$ over all $u \in \calU'$ and $u \in \calU''$, respectively.
For every finite assignment $\vtau$ that is compatible with $u_1, \ldots, u_n$, there is a finite assignment $\hat{\vtau}$ that is compatible with $u_1, \ldots, u_n$ such that
\begin{enumerate}
\item\label{hu:outside} $\hat{\tau}_l = \tau_l$ for all $l \in [z] \setminus S$,
\item\label{hu:same} $\hat{\tau}(S) = \tau(S)$ and $f(\hat{\vtau}, S) \geq f(\vtau, S)$, and
\item\label{hu:balanced} $\abs{\hat{\tau}(S') - \hat{\tau}(S'')} \leq \frac{n}{q} \cdot \xi$.
\end{enumerate}
\end{lemma}

\begin{proof}
We partition the list $u_1, \ldots, u_n$ into $n/q$ \emph{blocks} of $q$ consecutive units and treat every block separately.
Consider one block and denote its units by $v_1, \ldots, v_q$.
We compute the unit $G \coloneqq \textsc{Combine}(v_1, \ldots, v_q; qr)$.
As the radii of $v_1, \ldots, v_q$ sum up to at most $qr$, its sequence is $h_G = h_{v_1} \mconv \cdots \mconv h_{v_q}$.
For every finite entry $h_G(t)$, let $\vkappa(t) = (\kappa_1(t), \ldots, \kappa_q(t))$ denote its child witness indices.
We group the units of the block into the $q/2$ pairs $(v_1, v_2), (v_3, v_4), \ldots, (v_{q-1}, v_q)$ and define the vector $\va(t) \in \Z^{q/2}$ by
\[
  a_c(t) \coloneqq \kappa_{2c-1}(t) - \kappa_{2c}(t) \qquad \text{for } c \in [q/2] .
\]
Since $\abs{\kappa_c(t)} \leq r$, the entries of $\va(t)$ have absolute value at most $2r$, and $\norm{\va(t)}^2 \leq \frac{q}{2} \cdot (2r)^2 = 2qr^2$.
There are at most $2qr + 1 < 2^\theta$ finite entries $h_G(t)$.
Hence, \cref{lem:balancing} yields a vector $\vsigma \in \{-1, 1\}^{q/2}$ with $\abs{\langle \va(t), \vsigma \rangle} \leq 2\sqrt{\theta} \cdot \sqrt{2q} \cdot r$ for every finite entry $h_G(t)$.
As the left-hand side is an integer, we even have
\begin{equation}\label{eq:block-balanced}
  \abs{\langle \va(t), \vsigma \rangle} \leq \xi \qquad \text{for every finite entry } h_G(t).
\end{equation}
For every $c \in [q/2]$ with $\sigma_c = 1$, we put $v_{2c-1}$ into $\calU'$ and $v_{2c}$ into $\calU''$; if $\sigma_c = -1$, we put $v_{2c}$ into $\calU'$ and $v_{2c-1}$ into $\calU''$.
Doing this for all blocks, each of the sets $\calU'$ and $\calU''$ receives $n/2$ units.

\proofsubparagraph{Exchange argument.}
Let $\vtau$ be a finite assignment that is compatible with $u_1, \ldots, u_n$.
Consider again one block with units $v_1, \ldots, v_q$, let $S_G = S_{v_1} \cup \cdots \cup S_{v_q}$ and $t \coloneqq \tau(S_G)$.
Since $\vtau$ is finite and compatible with $v_1, \ldots, v_q$, we have $\abs{t} \leq qr$ and
\begin{equation}\label{eq:block-entry}
  h_G(t) \geq \sum_{c=1}^{q} h_{v_c}(\tau(S_{v_c})) \geq \sum_{c=1}^{q} f(\vtau, S_{v_c}) = f(\vtau, S_G) > \ninf .
\end{equation}
Thus, $h_G(t)$ is a finite entry with child witness indices $\vkappa(t)$.
For every $c \in [q]$, the entry $h_{v_c}(\kappa_c(t))$ is finite, and we let $\hat{\vtau}$ coincide on $S_{v_c}$ with the witness that is stored for this entry.
Then $\hat{\tau}(S_{v_c}) = \kappa_c(t)$ and $f(\hat{\vtau}, S_{v_c}) = h_{v_c}(\kappa_c(t))$, which shows that $\hat{\vtau}$ is compatible with $v_c$.
Moreover, $\hat{\tau}(S_G) = \sum_{c} \kappa_c(t) = t = \tau(S_G)$ and $f(\hat{\vtau}, S_G) = h_G(t) \geq f(\vtau, S_G)$ by~\eqref{eq:block-entry}.
We define $\hat{\vtau}$ in this way on all blocks and set $\hat{\tau}_l \coloneqq \tau_l$ for all $l \in [z] \setminus S$.
Then $\hat{\vtau}$ is finite, compatible with $u_1, \ldots, u_n$, and satisfies Properties~\ref{hu:outside} and~\ref{hu:same}.

\proofsubparagraph{Balance.}
By the construction of $\calU'$ and $\calU''$, the block considered above contributes
\[
  \hat{\tau}(S' \cap S_G) - \hat{\tau}(S'' \cap S_G) = \sum_{c=1}^{q/2} \sigma_c \cdot \bigl( \kappa_{2c-1}(t) - \kappa_{2c}(t) \bigr) = \langle \va(t), \vsigma \rangle
\]
to the difference $\hat{\tau}(S') - \hat{\tau}(S'')$, and this contribution has absolute value at most $\xi$ by~\eqref{eq:block-balanced}.
Summing over all $n/q$ blocks proves Property~\ref{hu:balanced}.

\proofsubparagraph{Running time.}
For one block, computing $G$ takes time $\Oh(q^2 r^2)$ by \cref{lem:combine}, and the vectors $\va(t)$ for all finite entries are obtained in time $\Oh(q^2 r)$.
These at most $2qr + 1$ vectors have dimension $d = q/2$, entries of absolute value at most $\Delta = 2r$, and at most $(2qr+1) \cdot q/2$ non-zero entries in total.
The algorithmic part of \cref{lem:balancing} applies because $\log(d\Delta+2)=\log(qr+2)\leq\log(2qr+1)<\theta$.
Hence, \cref{lem:balancing} takes time $\Oh(q^2 r \theta^4)$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.95cm,y=1cm,
    unitL/.style={draw, circle, inner sep=0pt, minimum size=6.2mm, font=\scriptsize},
    unitR/.style={draw, circle, inner sep=0pt, minimum size=6.2mm, font=\scriptsize, fill=black!22},
    arr/.style={-{Stealth[length=1.6mm]}, black!55}]
  \node[unitL] (u1) at (0,3) {$u_1$};
  \node[unitR] (u2) at (0.8,3) {$u_2$};
  \node[unitR] (u3) at (2.0,3) {$u_3$};
  \node[unitL] (u4) at (2.8,3) {$u_4$};
  \node[unitR] (u5) at (5.2,3) {$u_5$};
  \node[unitL] (u6) at (6.0,3) {$u_6$};
  \node[unitL] (u7) at (7.2,3) {$u_7$};
  \node[unitR] (u8) at (8.0,3) {$u_8$};
  \draw[rounded corners=3pt, black!50] (-0.55,2.55) rectangle (3.35,4.0);
  \draw[rounded corners=3pt, black!50] (4.65,2.55) rectangle (8.55,4.0);
  \node[font=\scriptsize] at (1.4,4.25) {block};
  \node[font=\scriptsize] at (6.6,4.25) {block};
  \node[font=\scriptsize] at (0.4,3.7) {$\sigma_1 = 1$};
  \node[font=\scriptsize] at (2.4,3.7) {$\sigma_2 = -1$};
  \node[font=\scriptsize] at (5.6,3.7) {$\sigma_1 = -1$};
  \node[font=\scriptsize] at (7.6,3.7) {$\sigma_2 = 1$};
  \node[font=\scriptsize, anchor=west] at (9.0,3) {node $v$ with bound $R_v$};
  \node[unitL] (l1) at (0.2,0.4) {$u_1$};
  \node[unitL] (l2) at (1.0,0.4) {$u_4$};
  \node[unitL] (l3) at (1.8,0.4) {$u_6$};
  \node[unitL] (l4) at (2.6,0.4) {$u_7$};
  \node[unitR] (r1) at (5.4,0.4) {$u_2$};
  \node[unitR] (r2) at (6.2,0.4) {$u_3$};
  \node[unitR] (r3) at (7.0,0.4) {$u_5$};
  \node[unitR] (r4) at (7.8,0.4) {$u_8$};
  \draw[rounded corners=3pt, black!50] (-0.35,-0.1) rectangle (3.15,0.9);
  \draw[rounded corners=3pt, black!50] (4.85,-0.1) rectangle (8.35,0.9);
  \node[font=\scriptsize] at (1.4,-0.4) {$\calU'$ (new block)};
  \node[font=\scriptsize] at (6.6,-0.4) {$\calU''$ (new block)};
  \node[font=\scriptsize, anchor=west] at (9.0,0.4) {bound $\bigl\lfloor \tfrac{1}{2}\bigl(R_v + \tfrac{n}{q}\xi\bigr)\bigr\rfloor$};
  \draw[arr] (u1) -- (l1);
  \draw[arr] (u4) -- (l2);
  \draw[arr] (u6) -- (l3);
  \draw[arr] (u7) -- (l4);
  \draw[arr] (u2) -- (r1);
  \draw[arr] (u3) -- (r2);
  \draw[arr] (u5) -- (r3);
  \draw[arr] (u8) -- (r4);
\end{tikzpicture}
\caption{One halving step for $n = 8$ units and $q = 4$ (\cref{lem:halve-units}). The units are grouped into blocks of $q$ units, and the units of a block are grouped into pairs. For every block, a sign vector $\vsigma$ decides which unit of each pair goes to $\calU'$ (white) and which to $\calU''$ (grey), such that all witnesses of the block are balanced. A half that still consists of more than $q$ units is treated in the same way with new blocks; in this example, each half consists of $q$ units and is combined into a new unit (\cref{lem:regroup}).}
\label{fig:regroup}
\end{figure}

\subsection{Regrouping}\label{sec:regroup}

A single application of \cref{lem:halve-units} to the initial units is not sufficient: it would allow us to split the $z$ sequences into two halves, but for the next step we would need witnesses for large sets of sequences.
Instead, we apply \cref{lem:halve-units} recursively with new blocks until only $q$ units are left, and combine these into a new unit.
In this way, a faithful partition into $n$ units is \emph{regrouped} into a faithful partition into $n/q$ units.
The crucial point is that the radius of the new units grows only by a factor of roughly $\sqrt{q}$, although each of them consists of $q$ old units.

\begin{lemma}[Regrouping]\label{lem:regroup}
Let $q \geq 2$ be a power of two, and let $\calU$ be a faithful partition into $n$ units of radius at most $r \geq 1$, where $n > q$ is a power of two and $qr \leq zU$.
Let $\theta \geq 1$ be an integer with $2^\theta > 2qr + 1$, let $\xi \coloneqq \floor{2r\sqrt{2\theta q}}$ and $\beta \coloneqq \log(n/q)$.
In time $\Oh\bigl((\beta+1) \cdot \tfrac{n}{q} \cdot (q^2 r^2 + q^2 r \theta^4)\bigr)$ we can compute a faithful partition $\calU^+$ into $n/q$ units of radius at most $D + \beta \cdot \xi$.
\end{lemma}

\begin{proof}
We construct a binary tree.
Every node $v$ of the tree is labelled with a set $\calU_v \subseteq \calU$ of units and a number $R_v \in \Z_{\geq 0}$; we write $S_v$ for the union of the sets $S_u$ over all $u \in \calU_v$.
The root is labelled with $\calU$ and $D$.
A node $v$ with $\abs{\calU_v} > q$ has two children $v'$ and $v''$, which are labelled with the sets $\calU_{v'} \coloneqq \calU'$ and $\calU_{v''} \coloneqq \calU''$ that \cref{lem:halve-units} computes for the units in $\calU_v$, and with the number
\[
  R_{v'} \coloneqq R_{v''} \coloneqq \Bigl\lfloor \frac{1}{2} \Bigl( R_v + \frac{\abs{\calU_v}}{q} \cdot \xi \Bigr) \Bigr\rfloor .
\]
A node $v$ with $\abs{\calU_v} = q$ is a leaf.
Since $n$ and $q$ are powers of two, every node of depth $j$ is labelled with $n_j \coloneqq n/2^j$ units, and the leaves are exactly the nodes of depth $\beta$.
For every leaf $v$, we compute the unit $u_v \coloneqq \textsc{Combine}(\calU_v; R_v)$.
The partition $\calU^+$ consists of the units $u_v$ for all leaves $v$.

\proofsubparagraph{Radii.}
We show by induction on $j$ that $R_v \leq D/2^j + j \cdot \frac{n_j}{q} \cdot \xi$ for every node $v$ of depth $j$.
This holds for the root.
If $v$ has depth $j$ and $v'$ is a child of $v$, then
\[
  R_{v'} \leq \frac{1}{2} \Bigl( \frac{D}{2^j} + j \cdot \frac{n_j}{q} \cdot \xi + \frac{n_j}{q} \cdot \xi \Bigr) = \frac{D}{2^{j+1}} + (j+1) \cdot \frac{n_{j+1}}{q} \cdot \xi .
\]
For a leaf $v$, we have $j = \beta$ and $n_\beta = q$, hence the unit $u_v$ has radius at most $R_v \leq D + \beta \cdot \xi$.

\proofsubparagraph{Faithfulness.}
Let $\vtau$ be a finite assignment with $\abs{\tau([z])} \leq D$.
Since $\calU$ is faithful, there is a finite assignment $\hat{\vtau}$ with $\hat{\tau}([z]) = \tau([z])$ and $f(\hat{\vtau}, [z]) \geq f(\vtau, [z])$ that is compatible with all units of $\calU$.
We modify $\hat{\vtau}$ step by step, without violating these properties, until additionally
\begin{equation}\label{eq:node-bound}
  \abs{\hat{\tau}(S_v)} \leq R_v
\end{equation}
holds for every node $v$ of the tree.
For the root, \eqref{eq:node-bound} holds since $S_v = [z]$ and $R_v = D$.
We process the inner nodes of the tree in the order of non-decreasing depth.
When we process a node $v$, the bound~\eqref{eq:node-bound} holds for $v$ and for all nodes whose parent has already been processed.
We replace $\hat{\vtau}$ by the assignment that \cref{lem:halve-units} provides for the units in $\calU_v$ and the current assignment $\hat{\vtau}$.
By Properties~\ref{hu:outside} and~\ref{hu:same}, the new assignment differs from the old one only on $S_v$, it is still finite and compatible with all units of $\calU$, the value $\hat{\tau}(S_v)$ is unchanged, and $f(\hat{\vtau}, [z])$ has not decreased.
In particular, $\hat{\tau}(S_{v^\ast})$ is unchanged for every node $v^\ast$ for which~\eqref{eq:node-bound} was already established, because $S_{v^\ast}$ either contains $S_v$ or is disjoint from $S_v$.
For the two children $v'$ and $v''$ of $v$, we have $\hat{\tau}(S_{v'}) + \hat{\tau}(S_{v''}) = \hat{\tau}(S_v)$, and Property~\ref{hu:balanced} yields
\[
  \abs{\hat{\tau}(S_{v'})} \leq \frac{1}{2} \Bigl( \abs{\hat{\tau}(S_v)} + \frac{\abs{\calU_v}}{q} \cdot \xi \Bigr) \leq \frac{1}{2} \Bigl( R_v + \frac{\abs{\calU_v}}{q} \cdot \xi \Bigr) .
\]
As $\hat{\tau}(S_{v'})$ is an integer, this shows~\eqref{eq:node-bound} for $v'$, and the same holds for $v''$.

After all inner nodes have been processed, \eqref{eq:node-bound} holds for every leaf $v$.
Since $\hat{\vtau}$ is compatible with the units in $\calU_v$, it is also compatible with $u_v$ by \cref{lem:combine}.
Hence, $\calU^+$ is faithful.

\proofsubparagraph{Running time.}
The nodes of a fixed depth $j < \beta$ are labelled with $n$ units in total.
Thus, the applications of \cref{lem:halve-units} for all nodes of depth $j$ take time $\Oh\bigl(\tfrac{n}{q} \cdot (q^2 r^2 + q^2 r \theta^4)\bigr)$.
By \cref{lem:combine}, computing the units $u_v$ for the $n/q$ leaves takes time $\Oh\bigl(\tfrac{n}{q} \cdot q^2 r^2\bigr)$.
\end{proof}

\subsection{Computing a Window of the Convolution}\label{sec:window}

We are now ready to state the main result of this section.

\begin{theorem}[Window of the convolution of many sequences]\label{thm:window}
Let $f_1,\ldots,f_z$ be sequences of radius $U\geq1$, where $z\geq2$ is a power of two, and let $D\in[0,U]$.
For every fixed $\varepsilon>0$, all entries of $F=f_1\mconv\cdots\mconv f_z$ in $[-D,D]$ can be computed deterministically, with a witness for each finite entry, in time
\[
  \Otilde\bigl(z^{1+\varepsilon}U^2\bigr).
\]
Here $\Otilde$ hides factors polynomial in $\log(2zU)$ whose degree may depend on $\varepsilon$.
\end{theorem}

\begin{proof}
We may assume that $\varepsilon$ is rational and at most one, since a smaller positive exponent suffices.
Set $\zeta=\log z$, $\theta=\ceil{\log(4zU)}$ and
\[
  q=2^{\ceil{\varepsilon\zeta}}.
\]
Thus $q$ is a power of two with $2\leq q\leq z$ and $z^\varepsilon\leq q<2z^\varepsilon$.
We first analyse the algorithm for any power of two $q\in[2,z]$ and use this specific choice only in the final time bound.
Let $\calU_0$ be the faithful partition into the $z$ initial units.
In round $i = 1, 2, \ldots$, we proceed as follows.
If $\calU_{i-1}$ consists of more than $q$ units, we apply \cref{lem:regroup} to $\calU_{i-1}$ and obtain a faithful partition $\calU_i$.
Otherwise, we compute $u^\star=\textsc{Combine}(\calU_{i-1};D)$, output $h_{u^\star}(t)$ for $t\in[-D,D]$ with a witness for each finite entry, and stop.
After $i$ regroupings, $\calU_i$ contains $z/q^i$ units. The last round therefore has index $R=\ceil{\zeta/\log q}$.

\proofsubparagraph{Correctness.}
Let $t \in [-D, D]$.
Every finite entry $h_{u^\star}(t)$ has a witness, that is, an assignment $\vtau$ with $\tau([z]) = t$ and $f(\vtau, [z]) = h_{u^\star}(t)$.
Thus $h_{u^\star}(t) \leq F(t)$.
For the converse, assume $F(t) > \ninf$ and let $\vtau$ be a finite assignment with $\tau([z]) = t$ and $f(\vtau, [z]) = F(t)$.
Since $\calU_{R - 1}$ is faithful, there is an assignment $\hat{\vtau}$ with $\hat{\tau}([z]) = t$ and $f(\hat{\vtau}, [z]) \geq F(t)$ that is compatible with every unit of $\calU_{R-1}$.
By \cref{lem:combine}, $\hat{\vtau}$ is compatible with $u^\star$, which means $h_{u^\star}(t) \geq f(\hat{\vtau}, [z]) \geq F(t)$.
An explicit witness of an entry of $h_{u^\star}$ is obtained by expanding the child witness indices recursively.
This takes time $\Oh(z)$ per entry and $\Oh(zU)$ for all entries, which is dominated by the running time that we show below.

\proofsubparagraph{Radii.}
Let $r_0=U$. For $1\leq i<R$, let $r_i$ be the maximum of $U$ and the largest radius of a unit in $\calU_i$.
In round $i < R$, we apply \cref{lem:regroup} with $r = r_{i-1}$.
Every unit in $\calU_i$ is obtained by combining $q$ units of $\calU_{i-1}$.
Hence $r_i \leq q \cdot r_{i-1}$ by \cref{def:combine}, and inductively $r_i \leq q^i U$.
In every round $i < R$ we have $q^i < z$, and therefore $q r_{i-1} \leq zU$ and $2 q r_{i-1} + 1 \leq 2zU + 1 < 2^\theta$.
Thus, $\theta$ is a valid choice for \cref{lem:regroup} in all rounds.
Moreover, \cref{lem:regroup} is applied with $\beta \leq \zeta$ and yields
\[
  r_i \leq D + \zeta \cdot 2 r_{i-1} \sqrt{2\theta q} \leq 3 \zeta \sqrt{2\theta q} \cdot r_{i-1} ,
\]
where we used $D \leq U \leq r_{i-1}$ and $\zeta \sqrt{2\theta q} \geq 1$.
Consequently, $U \leq r_i \leq (18 \zeta^2 \theta q)^{i/2} \cdot U$ for all $i < R$.

\proofsubparagraph{Running time.}
In round $i < R$, \cref{lem:regroup} is applied to $n = z/q^{i-1}$ units of radius at most $r_{i-1}$.
Since $\beta+1\leq\zeta$ and $r_{i-1}\geq U$, the time for this round is at most
\begin{align*}
  &\Oh\left(\zeta\,\frac{z}{q^i}\,q^2 r_{i-1}^2
            \left(1+\frac{\theta^4}{r_{i-1}}\right)\right)\\
  &\qquad = \Oh\left(\zeta zqU^2(18\zeta^2\theta)^{i-1}
            \left(1+\frac{\theta^4}{U}\right)\right).
\end{align*}
The last round combines $n'=z/q^{R-1}\leq q$ units. By \cref{lem:combine}, its cost is at most
$\Oh(n'q r_{R-1}^2)=\Oh(zqU^2(18\zeta^2\theta)^{R-1})$.
Summing the geometric series and including witness recovery gives a total running time of
\begin{equation}\label{eq:window-cost}
  \Oh\left(\zeta zqU^2(18\zeta^2\theta)^{R-1}
            \left(1+\frac{\theta^4}{U}\right)\right).
\end{equation}
For $q=2^{\ceil{\varepsilon\zeta}}$ we have $q<2z^\varepsilon$ and $R\leq\ceil{1/\varepsilon}$.
Thus the factors other than $zqU^2$ in~\eqref{eq:window-cost} are polynomial in $\log(2zU)$ for fixed $\varepsilon$.
\end{proof}
\section{Putting It All Together}\label{sec:together}

Fix $\varepsilon>0$. After the feasibility check and the case $W=0$ from \cref{sec:prelim}, the algorithm proceeds as follows.
\begin{enumerate}
\item\label{step:reference} Compute the reference solution $\vg$ with \cref{lem:reference}. If $\vg$ is reported to be optimal, return $\vg$. Otherwise, let $D \coloneqq c - w(\vg)$.
\item\label{step:kernel} Compute the set $\calR$ of changes with \cref{lem:kernel} and the set $\calA$ of active classes.
\item\label{step:pools} Compute the pools $Q_1, \ldots, Q_z$ with \cref{lem:pools}.
\item\label{step:sequences} Compute the sequences $f_1, \ldots, f_z$ of the pools with \cref{lem:pool-sequences}.
\item\label{step:window} If $z=1$, let $F=f_1$. Otherwise use \cref{thm:window} with exponent parameter $\varepsilon/2$ to compute $F=f_1\mconv\cdots\mconv f_z$ on $[-D,D]$ together with witnesses.
\item\label{step:output} Choose $t^\star \in [0, D]$ such that $F(t^\star)$ is maximum. Use the witness of $F(t^\star)$ to obtain indices $t_1, \ldots, t_z$ with $\sum_{l} t_l = t^\star$ and $\sum_{l} f_l(t_l) = F(t^\star)$, and apply the union of the change sets attaining $f_1(t_1), \ldots, f_z(t_z)$ to $\vg$. Return the resulting solution.
\end{enumerate}

\mainthm*

\begin{proof}
We first show that the algorithm above is correct.
By \cref{lem:pool-sequences}, we have $\Pi^\star = \max_{t \in [0,D]} F(t) = F(t^\star)$, and \cref{thm:window} is applicable in Step~\ref{step:window} because $D \leq W - 1 \leq U$.
The union of the change sets in Step~\ref{step:output} is a change set with weight change $t^\star \in [0, D]$ and profit change $\Pi^\star$.
Hence, the returned solution is feasible and has profit $p(\vg) + \Pi^\star$, which is optimal by \cref{cor:reduced}.

Steps~\ref{step:reference} and~\ref{step:kernel} take $\Oh(n+W)$ time.
By \cref{lem:pools,lem:pool-sequences}, Steps~\ref{step:pools} and~\ref{step:sequences} take $\Oh(kW^2 b^3\Lam^5)=\Oh(kW^2\Lam^{17})$ time, since $b=192\Lam^4$.
If $z=1$, the table for Step~\ref{step:window} is already available.
Otherwise $z\leq 6k/b$ and $U=bW$, so
\[
  zU\leq 6kW\leq12W^2
  \qquad\text{and}\qquad
  zU^2\leq 6kbW^2.
\]
Since $z\leq 6k\leq12W$, \cref{thm:window} with parameter $\varepsilon/2$ bounds the time for Step~\ref{step:window} by
\[
  \Otilde\bigl(z^{1+\varepsilon/2}U^2\bigr)
  =\Oh\bigl(kW^{2+\varepsilon/2}\Lam^{\Oh(1)}\bigr).
\]
Here $\log(2zU)=\Oh(\Lam)$ and the exponent of $\Lam$ may depend on $\varepsilon$.
In Step~\ref{step:output} we scan $D+1\leq W$ entries, recover the $z$ indices and apply the stored changes to the reference solution. This takes $\Oh(n+W+z)$ time, since the pools are disjoint.
For fixed $\varepsilon>0$, every fixed power of $\Lam$ is $\Oh(W^{\varepsilon/2})$.
The total time is therefore $\Oh(n+kW^{2+\varepsilon})$, which is $\Oh(n+W^{3+\varepsilon})$ since $k\leq2W$.
\end{proof}

\subparagraph*{A more precise bound.}
One can also choose the block size directly from the input.
For $W\geq4$ and $z\geq2$, put $a=\ceil{\sqrt{\Lam\ceil{\log\Lam}}}$ and $q=2^{\min\{\zeta,a\}}$, where $\zeta=\log z$.
Then $\log q\leq a$ and $R-1\leq\zeta/a$, since $R=1$ when $a\geq\zeta$.
Both $\zeta$ and $\theta=\ceil{\log(4zU)}$ are $\Oh(\Lam)$, so
\[
  \log\bigl(q(18\zeta^2\theta)^{R-1}\bigr)
  =\Oh\left(a+\frac{\Lam\log\Lam}{a}\right)
  =\Oh\bigl(\sqrt{\Lam\log\Lam}\bigr).
\]
By~\eqref{eq:window-cost} and $zU^2\leq6kbW^2$, the whole algorithm takes
$\Oh\bigl(n+kW^2 2^{C\sqrt{\log W\cdot\log\log W}}\bigr)$ time for an absolute constant $C$.
This estimate also covers $z=1$, when the algorithm needs no convolution.

Finally, we derive the result for the convolution of many sequences.
The reduction to \mckp is due to Vaughn~\cite[Corollary~17]{Vaughn26}.

\convcor*

\begin{proof}
Let $h_1, \ldots, h_z$ be the given sequences and let $t$ be the index of the requested entry of $h_1 \mconv \cdots \mconv h_z$.
For $i \in [z]$, let $I_i$ be the set of indices of the finite entries of $h_i$.
If a list is empty, return $\ninf$ as soon as its header is read. Every earlier list has at least one pair, so this check costs $\Oh(n+1)$ even if many lists are empty.
Scan each nonempty list for its minimum index $\alpha_i$. Subtract $\alpha_i$ from its indices and $\sum_i\alpha_i$ from $t$. Continue to write $I_i$ and $h_i$ for the shifted support and sequence. Each $I_i$ now has minimum zero, so the maximum within-class weight range in the reduction is $W=\max_i\max I_i\leq w$. If $t<0$ or $t>\sum_i\max I_i$, return $\ninf$.
We define
\[
  M \coloneqq 1 + \sum_{i=1}^{z} \Bigl( \max_{a \in I_i} h_i(a) - \min_{a \in I_i} h_i(a) \Bigr)
\]
and construct an instance of \mckp with $z$ classes and capacity $t$, where the $i$-th class contains an item of weight $a$ and profit $M \cdot a + h_i(a)$ for every $a \in I_i$.
Computing the extrema in each list and constructing all $n$ items takes $\Oh(n)$ time.

If the instance is infeasible, the requested entry is $\ninf$.
Otherwise, we compute an optimal solution $\vx$ with \cref{thm:main}.
Let $a_i$ be the index selected in class $i$. If $w(\vx)=t$, return $\sum_i h_i(a_i)$ from the original values attached to the selected items. Otherwise return $\ninf$.
For correctness, the sums of original values for any two selections differ by at most $M-1$. Increasing the total weight by at least one increases the weight contribution to the transformed profit by at least $M$. Thus a larger feasible weight always gives a strictly larger transformed profit. At equal weights, comparing transformed profits is equivalent to comparing the sums of the original values. An optimum therefore has weight $t$ whenever $t$ is attainable, and its original values sum to the requested convolution entry.
The construction and recovery take $\Oh(n)$ time. Since $W\leq w$ and $k\leq2W$, \cref{thm:main} gives the claimed total time of $\Oh(n+w^{3+\varepsilon})$ for every fixed $\varepsilon>0$.
\end{proof}
\section{Beyond Cubic Time}\label{sec:fast}

The algorithm of \cref{sec:together} uses the $(\max,+)$-convolution only in Step~\ref{step:window}, and there only as a black box.
Hence, a faster convolution algorithm immediately speeds up this step.
The dynamic programs of \cref{sec:halving}, however, take time $\Omega(W^2 k)$ in the worst case, no matter how fast two sequences can be convolved: they process up to $2Wk$ changes, each of them for $\Omega(W)$ different weight changes.
In this section, we replace these dynamic programs by convolutions as well and prove \cref{thm:fast}.
Two additional ingredients are needed.
\begin{itemize}
\item A pool may consist of far more than $k$ classes, so that we cannot afford one convolution per class.
We therefore hash the classes of a pool into few \emph{buckets} and only consider change sets with at most one change per bucket.
The hash functions are provided by the explicit expanders of Guruswami, Umans and Vadhan~\cite{GuruswamiUV09}.
\item We work with \emph{budgets}: instead of the most profitable change set with weight change exactly $t$, we consider the most profitable change set with weight change at most $t$.
Then all sequences are monotone, which allows us to use the fast algorithms for bounded monotone sequences if the profits are small integers.
\end{itemize}
Apart from this, the algorithm is the same as before.
A reader who is only interested in \cref{thm:main} may skip this section.

\subsection{Monotone Sequences and Convolution Oracles}\label{sec:oracle}

\begin{definition}[Monotone sequences]\label{def:monotone}
A sequence $f$ is \emph{monotone} if there are integers $a \leq a'$ such that $f(t)$ is finite for all $t \in [a, a']$, $f(t) = \ninf$ for all $t \notin [a, a']$, and $f(t) \leq f(t+1)$ for all $t \in [a, a'-1]$.
The interval $[a, a']$ is the \emph{support} of $f$, and $a' - a + 1$ is its \emph{length}.
We also call the sequence without finite entries monotone; it has length $0$.
If all finite entries of a monotone sequence are integers, its \emph{span} is the difference between its largest and its smallest finite entry.
The sequence without finite entries has span $0$.
\end{definition}

\begin{observation}\label{obs:monotone}
Let $f_1$ and $f_2$ be monotone sequences with supports $[a_1, a_1']$ and $[a_2, a_2']$.
\begin{enumerate}
\item\label{mono:conv} The sequence $f_1 \mconv f_2$ is monotone with support $[a_1 + a_2, a_1' + a_2']$.
\item\label{mono:restrict} For every interval $I$, the sequence that coincides with $f_1$ on $I$ and is $\ninf$ elsewhere is monotone.
\item\label{mono:max} If $a_1' = a_2'$, then the pointwise maximum of $f_1$ and $f_2$ is monotone with support $[\min\{a_1, a_2\}, a_1']$.
\end{enumerate}
\end{observation}

\begin{proof}
An entry $(f_1 \mconv f_2)(t)$ is finite if and only if $t = t_1 + t_2$ for some $t_1 \in [a_1, a_1']$ and $t_2 \in [a_2, a_2']$, that is, if and only if $t \in [a_1 + a_2, a_1' + a_2']$.
Let $t$ be such an index with $t < a_1' + a_2'$, and let $t = t_1 + t_2$ be a decomposition with $(f_1 \mconv f_2)(t) = f_1(t_1) + f_2(t_2)$.
Then $t_1 < a_1'$ or $t_2 < a_2'$; by symmetry, we may assume $t_1 < a_1'$.
We obtain $(f_1 \mconv f_2)(t+1) \geq f_1(t_1 + 1) + f_2(t_2) \geq f_1(t_1) + f_2(t_2) = (f_1 \mconv f_2)(t)$.
The other two statements follow directly from the definition.
\end{proof}

We measure the running time of an algorithm for the convolution of monotone sequences in terms of their length and, for integer entries, their span.

\begin{definition}[Convolution oracles]\label{def:oracle}
Let $\rho \in [1, 2]$ and $\varphi \geq 0$ be constants, and let $\calT(N, V) \coloneqq N^{\rho} \cdot V^{\varphi}$.
A \emph{$(\rho, \varphi)$-oracle} is a deterministic algorithm that, for all integers $N, V \geq 1$, computes the $(\max,+)$-convolution of two monotone sequences with integer entries, length at most $N$ and span at most $V$, together with a witness for every finite entry, in time $\Oh(\calT(N, V))$.
A $(\rho, 0)$-oracle is \emph{general} if it does so for arbitrary monotone sequences of length at most $N$.
\end{definition}

For example, the naive algorithm is a general $(2, 0)$-oracle.
Throughout this section, we fix a $(\rho, \varphi)$-oracle with cost function $\calT$.
If the oracle is not general, we assume that all profits are integers, and we let $P \coloneqq \pmax$ denote the maximum profit range within a class; we may assume $P \geq 1$, since otherwise every solution of minimum weight is optimal.
Then every change $(i,j)$ satisfies $\pi(i,j) \in [-P, P]$.
If the oracle is general, the profits are arbitrary, we set $P \coloneqq 1$, and all statements about integer entries and spans are to be ignored.
Furthermore, $\bb \geq 2$ denotes an integer that plays the role of the parameter $b$ of \cref{sec:halving}; we fix its value in \cref{lem:fast-pools}.

\subsection{Buckets}\label{sec:buckets}

\begin{definition}[Bucketings]\label{def:bucketing}
A \emph{bucketing} of a non-empty pool $Q$ is a sequence $\frakB = (B_1, \ldots, B_\beta)$ of pairwise disjoint non-empty sets with $B_1 \cup \cdots \cup B_\beta = Q$; these sets are called \emph{buckets}.
A change set $Y$ is \emph{$\frakB$-injective} if the classes of $Q$ changed by $Y$ lie in distinct buckets.
An \emph{interval} of $\frakB$ is a set $J = \{B_x, B_{x+1}, \ldots, B_{x'}\}$ of consecutive buckets, and $Q_J \coloneqq B_x \cup \cdots \cup B_{x'}$ denotes the set of classes in these buckets.
The \emph{dyadic intervals} of $\frakB$ are defined as in \cref{def:pool}, with the buckets in the role of the classes.
\end{definition}

As before, the dyadic intervals of $\frakB$ form a binary tree of depth $\ceil{\log \beta}$ with $\beta$ leaves, and the dyadic intervals of the same depth are pairwise disjoint.

\begin{definition}[Budget tables]\label{def:budget-table}
Let $\frakB$ be a bucketing of a non-empty pool, let $J$ be a dyadic interval of $\frakB$, $e \in [0, \min\{\bb, \abs{J}\}]$ and $t \in [-eW, eW]$.
We define
\[
  \bar{E}_J(e, t) \coloneqq \max \{ \pi(Y) \mid Y \subseteq \calR[Q_J] \text{ is a $\frakB$-injective change set with } \abs{Y} = e \text{ and } \delta(Y) \leq t \} ,
\]
where the maximum over the empty set is $\ninf$.
For every finite entry $\bar{E}_J(e, t)$ with $e \geq 1$, we fix one change set that attains the maximum and call it the \emph{canonical change set} $\bar{Y}_J^e(t)$ of $\frakB$.
\end{definition}

In contrast to \cref{def:canonical}, the number $t$ is only an upper bound for the weight change, which we call a \emph{budget}.
For fixed $J$ and $e$, we regard $\bar{E}_J(e, \cdot)$ as a sequence whose entries outside of $[-eW, eW]$ are $\ninf$.
A change set that is admissible for the budget $t$ is also admissible for every larger budget.
Hence, this sequence is monotone.
Its support is of the form $[a, eW]$: the entry $\bar{E}_J(e, eW)$ is finite, because every bucket contains an active class and $J$ consists of at least $e$ buckets.
For $e = 0$, its only finite entry is $\bar{E}_J(0, 0) = 0$.
Every finite entry is the profit change of at most $\bb$ changes; for integral profits, it is therefore an integer in $[-\bb P, \bb P]$.

\begin{lemma}[Tables of a bucketing]\label{lem:bucket-tables}
Let $\frakB$ be a bucketing of a non-empty pool $Q$ with $\beta$ buckets.
All sequences $\bar{E}_J(e, \cdot)$ of $\frakB$ can be computed in time
\[
  \Oh\bigl( \abs{\calR[Q]} + \beta \cdot \bigl( W + \bb^2 \cdot \calT(3\bb W, 2\bb P) \bigr) \bigr) .
\]
Afterwards, every canonical change set of $\frakB$ can be reported in time $\Oh(\bb \cdot (\log \beta + 1))$.
\end{lemma}

\begin{proof}
We compute the sequences bottom-up along the tree of dyadic intervals.

\proofsubparagraph{Leaves.}
Let $J$ consist of a single bucket $B$.
Then $\bar{E}_J(0, 0) = 0$, and $\bar{E}_J(1, t)$ is the largest profit change of a change in $\calR[B]$ whose weight change is at most $t$.
We first determine, for every $d \in [-W, W]$, a most profitable change in $\calR[B]$ with weight change exactly $d$, and then take prefix maxima.
With every finite entry, we store a change that attains it.
This takes time $\Oh(\abs{\calR[B]} + W)$ for the bucket $B$ and $\Oh(\abs{\calR[Q]} + \beta W)$ for all leaves.

\proofsubparagraph{Inner nodes.}
Let $J$ be a dyadic interval with halves $J'$ and $J''$.
We claim that, for all $e \in [0, \min\{\bb, \abs{J}\}]$ and $t \in [-eW, eW]$,
\begin{equation}\label{eq:budget-recurrence}
  \bar{E}_J(e, t) = \max_{e' + e'' = e} \bigl( \bar{E}_{J'}(e', \cdot) \mconv \bar{E}_{J''}(e'', \cdot) \bigr)(t) ,
\end{equation}
where the maximum is taken over all $e' \in [0, \min\{\bb, \abs{J'}\}]$ and $e'' \in [0, \min\{\bb, \abs{J''}\}]$ with $e' + e'' = e$.
If the right-hand side is finite, there are numbers $e' + e'' = e$ and $t' + t'' = t$ as well as $\frakB$-injective change sets $Y' \subseteq \calR[Q_{J'}]$ and $Y'' \subseteq \calR[Q_{J''}]$ with $\abs{Y'} = e'$, $\abs{Y''} = e''$, $\delta(Y') \leq t'$ and $\delta(Y'') \leq t''$ whose profit changes sum up to the right-hand side.
Their union is a $\frakB$-injective change set with $e$ changes and weight change at most $t$, which shows \enquote{$\geq$}.
For the converse, let $Y$ be a change set that attains $\bar{E}_J(e, t)$, and let $Y' \coloneqq Y \cap \calR[Q_{J'}]$, $Y'' \coloneqq Y \cap \calR[Q_{J''}]$, $e' \coloneqq \abs{Y'}$ and $e'' \coloneqq \abs{Y''}$.
Both sets are $\frakB$-injective, hence $e' \leq \min\{\bb, \abs{J'}\}$ and $e'' \leq \min\{\bb, \abs{J''}\}$.
We have $\delta(Y') \in [-e'W, e'W]$, $\delta(Y'') \in [-e''W, e''W]$ and $\delta(Y') + \delta(Y'') \leq t \leq e'W + e''W$.
Thus, there are integers $t' \in [\delta(Y'), e'W]$ and $t'' \in [\delta(Y''), e''W]$ with $t' + t'' = t$.
Since $\bar{E}_{J'}(e', t') \geq \pi(Y')$ and $\bar{E}_{J''}(e'', t'') \geq \pi(Y'')$, the right-hand side of~\eqref{eq:budget-recurrence} is at least $\pi(Y)$.

All sequences in~\eqref{eq:budget-recurrence} are monotone with length at most $2\bb W + 1 \leq 3\bb W$ and, for integral profits, span at most $2\bb P$.
Hence, we can evaluate~\eqref{eq:budget-recurrence} for all $e$ and $t$ with at most $(\bb + 1)^2$ calls of the oracle; note that the pointwise maximum of the results for a fixed $e$ is again monotone by \cref{obs:monotone}, since the supports of all these results end at $eW$.
This takes time $\Oh(\bb^2 \cdot \calT(3\bb W, 2\bb P))$ for the interval $J$, because $\calT(N, V) \geq N$.
With every finite entry $\bar{E}_J(e, t)$, we store numbers $e'$ and $t'$ that attain the maximum.
As there are fewer than $\beta$ inner nodes, the claimed running time follows.

\proofsubparagraph{Canonical change sets.}
For a finite entry $\bar{E}_J(e, t)$ with $e \geq 1$, a change set that attains it is obtained by following the stored information: at an inner node, we continue with the entries $\bar{E}_{J'}(e', t')$ and $\bar{E}_{J''}(e - e', t - t')$, where we skip a half whose number of changes is zero, and at a leaf we output the stored change.
We declare the resulting change set to be the canonical change set $\bar{Y}_J^e(t)$.
The visited nodes lie on at most $e \leq \bb$ paths from $J$ to a leaf, each of which has at most $\ceil{\log \beta} + 1$ nodes.
\end{proof}

\subsection{Halving a Pool with Buckets}\label{sec:fast-halving}

The following lemma is the counterpart of \cref{lem:halve-pool}.
The exchange argument uses intervals in which the changed classes occupy distinct buckets.
We use several bucketings and count the changes involved in a collision for each one.
For a bucketing $\frakB$ of a pool $Q$ and a change set $Y$, a bucket containing at least two classes changed by $Y$ is called \emph{crowded}.
We write $\chi_{\frakB}(Y)$ for the number of changes in all crowded buckets combined.

\begin{lemma}[Halving a pool with buckets]\label{lem:fast-halve}
Let $Q$ be a pool with $\abs{Q} \geq 2$, let $\frakB_1, \ldots, \frakB_G$ be bucketings of $Q$ with at most $\beta \geq 2$ buckets each, let $H \coloneqq \ceil{\log \beta}$, and let $\theta \geq 1$ be an integer with $2^\theta \geq \max\{\abs{Q}, 6 G \beta \bb^2 W\}$.
In time
\[
  \Oh\bigl( G \cdot \abs{\calR[Q]} + G \beta \cdot \bigl( \bb^2 \cdot \calT(3\bb W, 2\bb P) + \bb^3 W \theta^4 \bigr) \bigr)
\]
we can compute a partition of $Q$ into two pools $Q'$ and $Q''$ with the following property.
For every real number $s \geq \bb$, every change set $Y$ with $\abs{Y[Q]} \leq s$ and every $y \in [G]$, there is a change set $\hat{Y}$ such that
\begin{enumerate}
\item\label{fh:outside} $\hat{Y}[\calA \setminus Q] = Y[\calA \setminus Q]$,
\item\label{fh:same} $\delta(\hat{Y}) \leq \delta(Y)$, $\pi(\hat{Y}) \geq \pi(Y)$ and $\abs{\hat{Y}[Q]} = \abs{Y[Q]}$, and
\item\label{fh:balanced} $\max\{\abs{\hat{Y}[Q']}, \abs{\hat{Y}[Q'']}\} \leq \frac{s}{2} + \sqrt{2 \theta H \cdot s \cdot \bigl(\frac{s}{\bb} + \frac{\chi}{2}\bigr)} + \frac{\chi}{2}$, where $\chi \coloneqq \chi_{\frakB_y}(Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We compute the sequences $\bar{E}_J(e, \cdot)$ and all canonical change sets of the bucketings $\frakB_1, \ldots, \frakB_G$ with \cref{lem:bucket-tables}.
A bucketing has fewer than $2\beta$ dyadic intervals, and for each of them there are at most $\bb$ choices for $e \geq 1$ and at most $2\bb W + 1 \leq 3 \bb W$ choices for $t$.
Hence, there are fewer than $6 G \beta \bb^2 W \leq 2^\theta$ canonical change sets in total.
As in the proof of \cref{lem:halve-pool}, we associate with every canonical change set the vector in $\{0,1\}^Q$ that indicates the changed classes, and we apply \cref{lem:balancing} to these vectors.
We obtain a sign vector $\vsigma \in \{-1, 1\}^Q$ such that
\begin{equation}\label{eq:fast-canonical-balanced}
  \Bigl\lvert \sum\nolimits_{(i,j) \in \bar{Y}} \sigma_i \Bigr\rvert \leq 2 \sqrt{\theta \cdot e}
  \qquad \text{for every canonical change set } \bar{Y} \text{ with } e \text{ changes,}
\end{equation}
and we define $Q' \coloneqq \{i \in Q \mid \sigma_i = 1\}$ and $Q'' \coloneqq \{i \in Q \mid \sigma_i = -1\}$.

\proofsubparagraph{Exchange argument.}
Let $s \geq \bb$, let $Y$ be a change set with $\abs{Y[Q]} \leq s$, and let $y \in [G]$.
We write $\frakB \coloneqq \frakB_y$ and $\chi \coloneqq \chi_{\frakB}(Y)$.
We partition the buckets of $\frakB$ into dyadic intervals, starting with the dyadic interval that consists of all buckets.
A dyadic interval $J$ with at least two buckets is \emph{split} into its two halves if $\abs{Y[Q_J]} > \bb$ or if $J$ contains a crowded bucket.
Otherwise, $J$ becomes a \emph{piece}.
Let $\calB$ be the resulting set of pieces.
We call a piece \emph{clean} if it does not contain a crowded bucket; a piece that is not clean consists of a single crowded bucket.
For a clean piece $J$, the change set $Y[Q_J]$ is $\frakB$-injective and consists of at most $\bb$ changes; if $J$ consists of a single bucket, this holds since $Y[Q_J]$ contains at most one change.

For every piece $J$, let $e_J \coloneqq \abs{Y[Q_J]}$.
For a clean piece $J$, we have $e_J \leq \min\{\bb, \abs{J}\}$ and $t_J \coloneqq \delta(Y[Q_J]) \in [-e_J W, e_J W]$.
If $e_J \geq 1$, then $Y[Q_J]$ is one of the change sets over which the maximum in the definition of $\bar{E}_J(e_J, t_J)$ is taken.
Hence, the canonical change set $\hat{Y}_J \coloneqq \bar{Y}_J^{e_J}(t_J)$ exists, and it satisfies $\abs{\hat{Y}_J} = e_J$, $\delta(\hat{Y}_J) \leq \delta(Y[Q_J])$ and $\pi(\hat{Y}_J) \geq \pi(Y[Q_J])$.
For a clean piece with $e_J = 0$, we set $\hat{Y}_J \coloneqq \emptyset$, and for a piece that is not clean, we set $\hat{Y}_J \coloneqq Y[Q_J]$.
We define
\[
  \hat{Y} \coloneqq Y[\calA \setminus Q] \cup \bigcup\nolimits_{J \in \calB} \hat{Y}_J .
\]
This is a change set, since the sets $Q_J$ with $J \in \calB$ form a partition of $Q$ and $\hat{Y}_J$ only changes classes of $Q_J$.
Properties~\ref{fh:outside} and~\ref{fh:same} hold by construction.

\proofsubparagraph{Number of pieces.}
The tree of dyadic intervals of $\frakB$ has depth at most $H$, and the intervals that are split have depth at most $H - 1$.
The split intervals of the same depth are pairwise disjoint.
Fewer than $s/\bb$ of them contain more than $\bb$ changes of $Y$, and at most $\chi/2$ of them contain a crowded bucket, because there are at most $\chi/2$ crowded buckets.
Thus, fewer than $H \cdot (s/\bb + \chi/2)$ intervals are split, and we obtain $\abs{\calB} \leq H \cdot (s/\bb + \chi/2) + 1 \leq 2H \cdot (s/\bb + \chi/2)$, where the last inequality uses $s \geq \bb$ and $H \geq 1$.

\proofsubparagraph{Balance.}
For a clean piece $J$ with $e_J \geq 1$, the numbers $\abs{\hat{Y}_J[Q']}$ and $\abs{\hat{Y}_J[Q'']}$ sum up to $e_J$ and differ by at most $2\sqrt{\theta \cdot e_J}$ by~\eqref{eq:fast-canonical-balanced}; hence, both are at most $e_J/2 + \sqrt{\theta \cdot e_J}$.
For a piece that is not clean, we only use $\abs{\hat{Y}_J[Q']} \leq e_J$, and the numbers $e_J$ of these pieces sum up to $\chi$.
With the Cauchy--Schwarz inequality, we obtain
\begin{align*}
  \abs{\hat{Y}[Q']} &\leq \sum_{J \in \calB} \frac{e_J}{2} + \sum_{J \in \calB \text{ clean}} \sqrt{\theta \cdot e_J} + \frac{\chi}{2}
  \leq \frac{s}{2} + \sqrt{\theta \cdot \abs{\calB} \cdot s} + \frac{\chi}{2} \\
  &\leq \frac{s}{2} + \sqrt{2 \theta H \cdot s \cdot \Bigl( \frac{s}{\bb} + \frac{\chi}{2} \Bigr)} + \frac{\chi}{2} ,
\end{align*}
and the same bound holds for $\abs{\hat{Y}[Q'']}$.
This proves Property~\ref{fh:balanced}.

\proofsubparagraph{Running time.}
By \cref{lem:bucket-tables}, the sequences of all bucketings are computed in time $\Oh(G \cdot \abs{\calR[Q]} + G \beta \cdot (W + \bb^2 \cdot \calT(3\bb W, 2\bb P)))$, and the fewer than $6G\beta \bb^2 W$ canonical change sets are extracted in time $\Oh(G \beta \cdot \bb^3 W \cdot (H + 1))$.
The vectors passed to \cref{lem:balancing} have dimension $\abs{Q}$, entries in $\{0, 1\}$ and at most $6 G \beta \bb^3 W$ non-zero entries in total.
Since $\log(\abs{Q}+2)\leq 1+\log\abs{Q}\leq 2\theta$, the algorithmic part of \cref{lem:balancing} applies.
Hence, the vector $\vsigma$ is computed in time $\Oh(\abs{Q} + G \beta \cdot \bb^3 W \theta^4)$.
The claim follows from $\abs{Q} \leq \abs{\calR[Q]}$ and $H \leq \theta$.
\end{proof}

If the bucketing $\frakB_y$ is injective on the classes that are changed by $Y$, then $\chi = 0$, and Property~\ref{fh:balanced} coincides with Property~\ref{halve:balanced} of \cref{lem:halve-pool}.
For the unknown optimal change set, we cannot expect to find such a bucketing among few candidates.
However, it suffices that only a small fraction of its changes lies in crowded buckets, and this is what expanders guarantee.

\subsection{Pools and Their Budget Sequences}\label{sec:fast-pools}

We obtain suitable bucketings from the following result on unbalanced expanders, which we state in the language of hash functions.

\begin{theorem}[Guruswami, Umans and Vadhan~{\cite[Theorem~1.3]{GuruswamiUV09}}]\label{thm:guv}
Let $\alpha > 0$ be a constant.
For all integers $N_0 \geq K \geq 2$ and every $\xi \in (0, 1)$, there are integers $G = \Oh\bigl( ((\log N_0) \cdot (\log K) / \xi)^{1 + 1/\alpha} \bigr)$ and $M \leq G^2 \cdot K^{1 + \alpha}$ and a function $\Gamma \colon [N_0] \times [G] \to [M]$ such that
\[
  \abs{\{ \Gamma(i, y) \mid i \in T,\ y \in [G] \}} \geq (1 - \xi) \cdot G \cdot \abs{T}
  \qquad \text{for every set } T \subseteq [N_0] \text{ with } \abs{T} \leq K .
\]
Moreover, every value $\Gamma(i, y)$ can be computed in time polynomial in $\log N_0 + \log G$.
\end{theorem}

In the terminology of~\cite{GuruswamiUV09}, the function $\Gamma$ describes an explicit bipartite graph with left-degree $G$ in which every set $T$ of at most $K$ left-vertices has at least $(1 - \xi) \cdot G \cdot \abs{T}$ neighbours.
We think of $\Gamma(\cdot, y)$ as a hash function with seed $y$.
For a set $T$ with $\abs{T} \leq K$, the sets $\{\Gamma(i, y) \mid i \in T\}$ for the $G$ seeds $y$ have at least $(1 - \xi) \cdot G \cdot \abs{T}$ elements in total.
Therefore,
\begin{equation}\label{eq:good-seed}
  \text{there is a seed } y \in [G] \text{ such that } \Gamma(\cdot, y) \text{ attains at least } (1 - \xi) \cdot \abs{T} \text{ distinct values on } T.
\end{equation}

The next lemma is the counterpart of \cref{lem:pools}.
In this subsection, the hidden constants, including the exponent in $\Lam^{\Oh(1)}$, may depend on $\alpha$, $\rho$ and $\varphi$.

\begin{lemma}[Pools via hashing]\label{lem:fast-pools}
For every constant $\alpha \in (0, 1]$, there is an integer constant $C \geq 4$ such that the following holds for $\bb \coloneqq C \cdot \Lam^4$.
In time $\Oh\bigl( k^{1 + \alpha} \cdot \calT(3\bb W, 2\bb P) \cdot \Lam^{\Oh(1)} \bigr)$ we can compute pairwise disjoint pools $Q_1, \ldots, Q_z$ with $Q_1 \cup \cdots \cup Q_z = \calA$, some of which may be empty, where $z$ is a power of two with $z \leq \max\{1, 6k/\bb\}$ and $z = 1$ if $k \leq \bb$, such that the following holds.
For every change set $Y$ with $\abs{Y} \leq k$ there is a change set $\hat{Y}$ with $\delta(\hat{Y}) \leq \delta(Y)$, $\pi(\hat{Y}) \geq \pi(Y)$ and $\abs{\hat{Y}[Q_l]} \leq \bb$ for all $l \in [z]$.
\end{lemma}

\begin{proof}
If $k \leq \bb$, the statement holds with $z = 1$ and $Q_1 = \calA$.
Hence, assume $k > \bb$, which implies $W \geq 3$, $\Lam \geq 3$ and $\bb \geq 324$.
We define the numbers $s_j$ and $\zeta$ and the lists $\mathcal{Q}_0, \ldots, \mathcal{Q}_\zeta$ as in the proof of \cref{lem:pools}, with $\bb$ in place of $b$; the only difference is the way in which a pool is split.
The existence of $\zeta$ and the bounds $\zeta \leq \Lam$ and $z = 2^\zeta < 6k/\bb$ carry over, because their proofs only use $k \leq 2W$, $\Lam \geq 2$ and $b \geq 2\mathrm{e}$.

\proofsubparagraph{Hashing.}
We number the active classes consecutively and thereby identify them with elements of $[N_0]$, where $N_0 \coloneqq 4W^2 \geq \abs{\calA}$.
For $j \in [0, \zeta - 1]$, let $K_j \coloneqq \floor{s_j}$; then $\bb \leq K_j \leq k \leq N_0$.
Let $\Gamma_j \colon [N_0] \times [G_j] \to [M_j]$ be the function of \cref{thm:guv} for $N_0$, $K = K_j$ and $\xi \coloneqq 1/\bb$.
Since $\log N_0 \leq 2\Lam$ and $\log K_j \leq \Lam$, we have $G_j \leq G$ for all $j$, where $G \coloneqq \ceil{c'_\alpha \cdot (\Lam^2 \bb)^{1 + 1/\alpha}}$ for a constant $c'_\alpha \geq 1$ that depends only on $\alpha$ and, in particular, not on $C$.
Moreover, $M_j \leq G^2 \cdot s_j^{1+\alpha}$.

Consider a pool $Q$ in $\mathcal{Q}_j$ with $\abs{Q} \geq 2$.
For every seed $y \in [G_j]$, let $\frakB_y$ be the bucketing of $Q$ whose buckets are the non-empty sets among $\{i \in Q \mid \Gamma_j(i, y) = x\}$, $x \in [M_j]$.
These bucketings have at most $\beta \coloneqq \max\{2, \min\{\abs{Q}, M_j\}\}$ buckets.
We replace $Q$ by the two pools $Q'$ and $Q''$ that \cref{lem:fast-halve} computes for these bucketings and
\[
  \theta \coloneqq 3 \ceil{\log G} + 2 \ceil{\log \bb} + 3\Lam + 3 .
\]

\proofsubparagraph{Parameters.}
We have $\beta \leq G^2 \cdot (2W)^{2}$, because $M_j \leq G^2 \cdot k^{1 + \alpha}$, $k \leq 2W$ and $\alpha \leq 1$.
Hence, $6 G_j \beta \bb^2 W \leq 3 \cdot G^3 \bb^2 \cdot (2W)^3 \leq 2^\theta$, and $\abs{Q} \leq 4W^2 \leq 2^\theta$.
Thus, $\theta$ is a valid choice for \cref{lem:fast-halve}, and $H = \ceil{\log \beta} \leq 2\ceil{\log G} + 2\Lam$.
Since $\bb = C \Lam^4$ and $G \leq 2 c'_\alpha \cdot (\Lam^2 \bb)^{1 + 1/\alpha}$, there is a constant $c_\alpha \geq 1$ that depends only on $\alpha$ such that $\ceil{\log G}$ and $\ceil{\log \bb}$ are at most $c_\alpha \cdot (1 + \log C) \cdot \Lam$.
Consequently, $\theta \leq 11 c_\alpha (1 + \log C) \Lam$ and $H \leq 4 c_\alpha (1 + \log C) \Lam$, which yields $\theta H / \bb \leq 44 c_\alpha^2 (1 + \log C)^2 / (C \Lam^2)$.
We choose $C \geq 4$ so large that $44 c_\alpha^2 (1 + \log C)^2 \leq C/64$.
Then
\begin{equation}\label{eq:fast-eta}
  2\sqrt{\theta H / \bb} + \frac{1}{\bb} \leq \frac{1}{4\Lam} + \frac{1}{4\Lam} = \frac{1}{2\Lam} .
\end{equation}
Moreover, the numbers $G$, $\bb$, $\theta$ and $H$ are bounded by $\Lam^{\Oh(1)}$.

\proofsubparagraph{Correctness.}
As in the proof of \cref{lem:pools}, we show by induction on $j \in [0, \zeta]$ that for every change set $Y$ with $\abs{Y} \leq k$ there is a change set $\hat{Y}$ with $\delta(\hat{Y}) \leq \delta(Y)$, $\pi(\hat{Y}) \geq \pi(Y)$ and $\abs{\hat{Y}[Q]} \leq s_j$ for all pools $Q$ in $\mathcal{Q}_j$.
Let $j < \zeta$, let $\hat{Y}$ be the change set for $j$, and consider a pool $Q$ in $\mathcal{Q}_j$ with $\abs{Q} \geq 2$.
Let $T$ be the set of classes of $Q$ that are changed by $\hat{Y}$; then $\abs{T} \leq K_j$, as $\abs{T}$ is an integer.
By~\eqref{eq:good-seed}, there is a seed $y \in [G_j]$ such that $\hat{Y}$ changes classes in at least $(1 - 1/\bb) \cdot \abs{T}$ buckets of $\frakB_y$.
Let $\chi \coloneqq \chi_{\frakB_y}(\hat{Y})$.
The $\chi$ classes of $T$ in crowded buckets occupy at most $\chi/2$ buckets, and each other class of $T$ occupies a bucket of its own.
Hence $(1 - 1/\bb) \cdot \abs{T} \leq \abs{T} - \chi/2$, that is, $\chi \leq 2\abs{T}/\bb \leq 2 s_j/\bb$.
We replace $\hat{Y}$ by the change set that \cref{lem:fast-halve} provides for $Q$, $s = s_j$, the current set $\hat{Y}$ and this seed $y$.
By Property~\ref{fh:balanced} and~\eqref{eq:fast-eta}, the new change set has at most
\[
  \frac{s_j}{2} + \sqrt{2\theta H \cdot s_j \cdot \frac{2 s_j}{\bb}} + \frac{s_j}{\bb}
  = \Bigl( \frac{1}{2} + 2 \sqrt{\theta H/\bb} + \frac{1}{\bb} \Bigr) \cdot s_j \leq \Bigl( \frac{1}{2} + \frac{1}{2\Lam} \Bigr) \cdot s_j = s_{j+1}
\]
changes in each of the pools $Q'$ and $Q''$.
By Properties~\ref{fh:outside} and~\ref{fh:same}, the replacement modifies the change set only within $Q$, it neither increases its weight change nor decreases its profit change, and the number of changes in $Q$ stays the same.
The remaining arguments are identical to those in the proof of \cref{lem:pools}.

\proofsubparagraph{Running time.}
Consider the computation of $\mathcal{Q}_{j+1}$ from $\mathcal{Q}_j$.
Evaluating $\Gamma_j$ for all active classes and all seeds and sorting the classes of every pool by their hash values takes time $\Oh(\abs{\calA} \cdot G \cdot \Lam^{\Oh(1)})$.
The list $\mathcal{Q}_j$ consists of $2^j \leq z$ pairwise disjoint pools, and the bounds $\beta$ of these pools sum up to at most $2^{j+1} + G^2 \cdot 2^j s_j^{1 + \alpha}$.
Here $2^{j+1} \leq 12k$, and $2^j s_j^{1+\alpha} = k^{1+\alpha} \cdot 2^{-j\alpha} \cdot (1 + 1/\Lam)^{j(1+\alpha)} \leq \mathrm{e}^2 \cdot k^{1 + \alpha}$ because $j \leq \Lam$ and $\alpha \leq 1$.
By \cref{lem:fast-halve}, splitting all pools of $\mathcal{Q}_j$ therefore takes time
\[
  \Oh\bigl( G \cdot \abs{\calR} + G^3 \cdot k^{1+\alpha} \cdot \bigl( \bb^2 \cdot \calT(3\bb W, 2\bb P) + \bb^3 W \theta^4 \bigr) \bigr) .
\]
The claim follows from $\abs{\calA} \leq \abs{\calR} \leq 2Wk$, $W \leq \calT(3\bb W, 2\bb P)$ and $\zeta \leq \Lam$.
\end{proof}

For the pools of \cref{lem:fast-pools}, we use the following counterpart of \cref{def:pool-sequence}.

\begin{definition}[Budget sequence of a pool]\label{def:budget-sequence}
Let $Q_1, \ldots, Q_z$ be the pools of \cref{lem:fast-pools} and let $\bU \coloneqq \bb W$.
For $l \in [z]$, the \emph{budget sequence} of the pool $Q_l$ is the sequence $\bar{f}_l$ with
\[
  \bar{f}_l(t) \coloneqq \max \{ \pi(Y) \mid Y \subseteq \calR[Q_l] \text{ is a change set with } \abs{Y} \leq \bb \text{ and } \delta(Y) \leq t \}
\]
for $t \in [-\bU, \bU]$ and $\bar{f}_l(t) \coloneqq \ninf$ for $t \notin [-\bU, \bU]$.
\end{definition}

The empty change set shows $\bar{f}_l(t) \geq 0$ for all $t \in [0, \bU]$.
Thus, $\bar{f}_l$ is a monotone sequence of radius $\bU$ whose support is of the form $[a, \bU]$ with $a \leq 0$.
For integral profits, its finite entries are integers in $[-\bb P, \bb P]$.

\begin{lemma}[Budget sequences]\label{lem:budget-sequences}
The sequences $\bar{f}_1, \ldots, \bar{f}_z$ can be computed in time $\Oh\bigl( k \cdot \calT(3\bb W, 2\bb P) \cdot \Lam^{\Oh(1)} \bigr)$, and afterwards a change set that attains a given finite entry $\bar{f}_l(t)$ can be reported in time $\Lam^{\Oh(1)}$.
Moreover, $\Pi^\star = (\bar{f}_1 \mconv \cdots \mconv \bar{f}_z)(D)$.
\end{lemma}

\begin{proof}
For an empty pool, we have $\bar{f}_l(t) = 0$ for $t \in [0, \bU]$ and $\bar{f}_l(t) = \ninf$ for $t < 0$.
For the other pools, we use bucketings again, but now we need a bucketing that is injective on a given set of at most $\bb$ classes.
Let $N_0 = 4W^2$ as before, let $K \coloneqq \min\{\bb, N_0\}$, and let $\Gamma \colon [N_0] \times [G] \to [M]$ be the function of \cref{thm:guv} for $\alpha = 1$, $N_0$, $K$ and $\xi \coloneqq 1/(2\bb)$; in this proof, $G$ and $M$ denote the parameters of this function, which are bounded by $\Lam^{\Oh(1)}$.
By~\eqref{eq:good-seed}, for every set $T$ of at most $\bb$ active classes there is a seed $y$ such that $\Gamma(\cdot, y)$ attains at least $(1 - 1/(2\bb)) \cdot \abs{T} > \abs{T} - 1$ distinct values on $T$, which means that $\Gamma(\cdot, y)$ is injective on $T$.

Consider a non-empty pool $Q_l$.
For every seed $y \in [G]$, let $\frakB_y$ be the bucketing of $Q_l$ whose buckets are the non-empty sets among $\{i \in Q_l \mid \Gamma(i, y) = x\}$, $x \in [M]$, and let $\beta_y$ be its number of buckets.
With \cref{lem:bucket-tables}, we compute the sequences $\bar{E}^{(y)}(e, \cdot) \coloneqq \bar{E}_{J}(e, \cdot)$ for the dyadic interval $J$ that consists of all buckets of $\frakB_y$ and all $e \in [0, \min\{\bb, \beta_y\}]$.
We claim that, for every $t \in [-\bU, \bU]$,
\begin{equation}\label{eq:fbar}
  \bar{f}_l(t) = \max \bigl\{ \bar{E}^{(y)}\bigl(e, \min\{t, eW\}\bigr) \bigm| y \in [G],\ e \in [0, \min\{\bb, \beta_y\}],\ t \geq -eW \bigr\} .
\end{equation}
Every finite value on the right-hand side is the profit change of a change set $Y \subseteq \calR[Q_l]$ with $\abs{Y} = e \leq \bb$ and $\delta(Y) \leq \min\{t, eW\} \leq t$, which shows \enquote{$\geq$}.
Conversely, let $Y$ be a change set that attains $\bar{f}_l(t)$, and let $e \coloneqq \abs{Y} \leq \bb$.
There is a seed $y$ such that $\Gamma(\cdot, y)$ is injective on the classes that are changed by $Y$.
Then $Y$ is $\frakB_y$-injective, which implies $e \leq \beta_y$, and we have $-eW \leq \delta(Y) \leq \min\{t, eW\}$.
Hence $\bar{E}^{(y)}(e, \min\{t, eW\}) \geq \pi(Y) = \bar{f}_l(t)$.

\proofsubparagraph{Running time.}
The bucketings of all pools are determined in time $\Oh(\abs{\calA} \cdot G \cdot \Lam^{\Oh(1)})$.
For the pool $Q_l$, the sequences are computed in time $\Oh(G \cdot \abs{\calR[Q_l]} + G M \cdot (W + \bb^2 \cdot \calT(3\bb W, 2\bb P)))$ by \cref{lem:bucket-tables}, and~\eqref{eq:fbar} is evaluated for all $t$ in time $\Oh(G \cdot \bb \cdot \bU)$.
Summing over the at most $6k$ pools and using $\abs{\calR} \leq 2Wk$ yields the claimed running time.
If we store a pair $(y, e)$ that attains the maximum in~\eqref{eq:fbar} with every finite entry $\bar{f}_l(t)$, then the canonical change set of $\frakB_y$ for $J$, $e$ and the budget $\min\{t, eW\}$ attains $\bar{f}_l(t)$; for $e = 0$ this is the empty set.
By \cref{lem:bucket-tables}, it can be reported in time $\Oh(\bb \cdot (\log M + 1))$.

\proofsubparagraph{The optimal profit change.}
Let $\bar{F} \coloneqq \bar{f}_1 \mconv \cdots \mconv \bar{f}_z$.
If $\bar{F}(D)$ is finite, there are indices $t_1, \ldots, t_z$ with $\sum_l t_l = D$ and $\bar{F}(D) = \sum_l \bar{f}_l(t_l)$.
The union of change sets that attain $\bar{f}_1(t_1), \ldots, \bar{f}_z(t_z)$ is a change set $Y$ with $\delta(Y) \leq D$ and $\pi(Y) = \bar{F}(D)$.
If $\delta(Y) \geq 0$, then $\pi(Y) \leq \Pi^\star$ by the definition of $\Pi^\star$, and if $\delta(Y) < 0$, then $\pi(Y) \leq 0 \leq \Pi^\star$ by \cref{obs:changes}.
Hence $\bar{F}(D) \leq \Pi^\star$.

Conversely, by \cref{cor:reduced} there is a change set $Y^\star$ with $\abs{Y^\star} \leq k$, $\delta(Y^\star) \in [0, D]$ and $\pi(Y^\star) = \Pi^\star$.
Let $\hat{Y}$ be the change set that \cref{lem:fast-pools} provides for $Y^\star$, and let $d_l \coloneqq \delta(\hat{Y}[Q_l])$ for $l \in [z]$.
Then $d_l \in [-\bU, \bU]$, since $\abs{\hat{Y}[Q_l]} \leq \bb$, and $\sum_l d_l = \delta(\hat{Y}) \leq D \leq z \cdot \bU$.
Thus, there are integers $t_l \in [d_l, \bU]$ with $\sum_l t_l = D$.
We have $\bar{f}_l(t_l) \geq \pi(\hat{Y}[Q_l])$ for every $l \in [z]$, and therefore
\[
  \bar{F}(D) \geq \sum_{l=1}^{z} \bar{f}_l(t_l) \geq \pi(\hat{Y}) \geq \pi(Y^\star) = \Pi^\star . \qedhere
\]
\end{proof}

\subsection{Balancing the Weight with a Convolution Oracle}\label{sec:fast-window}

It remains to compute one entry of the convolution of the budget sequences.
For this purpose, we use the algorithm of \cref{sec:balancing} and replace the naive algorithm for the convolution of two sequences by the oracle.

\begin{lemma}[Window of the convolution with an oracle]\label{lem:window-oracle}
Let $f_1,\ldots,f_z$ be monotone sequences of radius $U\geq1$, where $z\geq2$ is a power of two, and let $D\in[0,U]$.
For a general oracle set $V_0=1$. Otherwise assume that all finite entries are integers in $[-V_0,V_0]$ for an integer $V_0\geq1$.
Let $\lambda=\max\{0,\rho/2+\varphi-1\}$.
For every fixed $\varepsilon>0$, all entries of $F=f_1\mconv\cdots\mconv f_z$ in $[-D,D]$ can be computed deterministically, with a witness for each finite entry, in time
\[
  \Otilde\bigl(z^{1+\lambda+\varepsilon}\calT(3U,2V_0)\bigr).
\]
The suppressed factors are polynomial in $\log(2zU)$, with degree depending only on the fixed parameters.
\end{lemma}

\begin{proof}
We use the algorithm from the proof of \cref{thm:window} with the same block size $q=2^{\ceil{\varepsilon\zeta}}$, where $\zeta=\log z$ and we may again assume that $\varepsilon$ is rational and at most one. We implement \textsc{Combine} with the oracle.
Apart from the running-time bounds, the proofs of \cref{lem:combine,lem:halve-units,lem:regroup} and the arguments for the correctness and for the radii in the proof of \cref{thm:window} do not depend on how the convolutions are computed or which witnesses are stored.
Hence, the correctness and the bounds on the radii carry over.
We have to show that the oracle is applicable and to bound the running time.

\proofsubparagraph{Combining units with the oracle.}
The sequences of the initial units are monotone.
By \cref{obs:monotone}, the convolution of monotone sequences and its restriction to an interval are monotone again.
Hence, the sequences of all units and all convolutions of such sequences are monotone.
If the oracle is not general, then the sequence of a unit $u$ has integer entries in $[-\abs{S_u} \cdot V_0, \abs{S_u} \cdot V_0]$, because every finite entry has a witness; the same holds for the convolution of the sequences of several units with $S_u$ replaced by the union of their sets.

Let $u_1, \ldots, u_s$ be units with pairwise disjoint sets of size $\nu$ and radii at most $r' \geq 1$, where $s \geq 2$ is a power of two.
To compute $\textsc{Combine}(u_1, \ldots, u_s; r)$, we arrange the units as the leaves of a complete binary tree and compute the convolution of the sequences below every node bottom-up.
For $\mu \in [\log s]$, there are $s/2^\mu$ nodes of height $\mu$.
Each of them requires the convolution of two monotone sequences of radius at most $2^{\mu - 1} r'$, hence of length at most $3 \cdot 2^{\mu - 1} r'$, and of span at most $2^{\mu} \nu V_0$.
Since $2^\mu \leq s$ and $\rho + \varphi \geq 1$, the nodes of height $\mu$ take time
\[
  \Oh\Bigl( \frac{s}{2^\mu} \cdot \bigl(2^{\mu} r'\bigr)^{\rho} \cdot \bigl(2^{\mu} \nu V_0\bigr)^{\varphi} \Bigr) = \Oh\bigl( s^{\rho + \varphi} \cdot r'^{\rho} \cdot (\nu V_0)^{\varphi} \bigr) .
\]
Thus, the unit is computed in time
\begin{equation}\label{eq:combine-oracle}
  \Oh\bigl( \log s \cdot s^{\rho + \varphi} \cdot r'^{\rho} \cdot (\nu V_0)^{\varphi} \bigr) ,
\end{equation}
and the child witness indices of an entry are obtained in time $\Oh(s)$ by following the witnesses from the root to the leaves.
In the algorithm of \cref{thm:window}, the operation \textsc{Combine} is only applied to lists of at most $q$ units whose length is a power of two.

\proofsubparagraph{Running time.}
Write $\theta=\ceil{\log(4zU)}$ and $R=\ceil{\zeta/\log q}\leq\ceil{1/\varepsilon}$.
At the start of round $i\in[R]$, each unit represents $\nu=q^{i-1}$ original sequences. By the radius bound in the proof of \cref{thm:window},
\[
  r_{i-1}\leq U\sqrt{\nu}\,(18\zeta^2\theta)^{(i-1)/2}.
\]
Thus $r_{i-1}$ is at most $U\sqrt{\nu}$ times a polynomial in $\log(2zU)$.

In a round $i<R$, each level of the regrouping tree has $z/(s\nu)$ calls to \textsc{Combine}, each on $s=q$ units.
In the last round there is a single call with $s=z/\nu\leq q$.
In both cases $s\nu\leq z$. By~\eqref{eq:combine-oracle}, the cost of the calls on one level is at most
\begin{align*}
  &\Otilde\left(\frac{z}{s\nu}\,s^{\rho+\varphi}
                  (U\sqrt{\nu})^\rho(\nu V_0)^\varphi\right)\\
  &\qquad=\Otilde\left(z\,s^{\rho/2}(s\nu)^{\rho/2+\varphi-1}
                           U^\rho V_0^\varphi\right)
   =\Otilde\left(z^{1+\lambda+\varepsilon}\calT(3U,2V_0)\right).
\end{align*}
The last bound uses $s^{\rho/2}\leq s\leq q<2z^\varepsilon$ and $(s\nu)^{\rho/2+\varphi-1}\leq z^\lambda$.

On each level that splits blocks, forming the witness vectors and applying \cref{lem:balancing} take time
\[
  \Oh\left(\frac{z}{q\nu}\,q^2r_{i-1}\theta^4\right)
    =\Otilde\left(\frac{zqU}{\sqrt{\nu}}\right)
    =\Otilde\bigl(z^{1+\varepsilon}U\bigr).
\]
This cost and the $\Oh(zU)$ time for reporting witnesses are covered by the same bound, since $\calT(3U,2V_0)\geq U$.
There are at most $\zeta+1$ levels per round and a constant number of rounds for fixed $\varepsilon$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:fast} and Its Consequences}\label{sec:fast-proofs}

We now have all ingredients for the second algorithm.
It coincides with the algorithm of \cref{sec:together} in Steps~\ref{step:reference} and~\ref{step:kernel}; the remaining steps are replaced by the following ones.
\begin{enumerate}
\item[3$'$.] Compute the pools $Q_1, \ldots, Q_z$ with \cref{lem:fast-pools}.
\item[4$'$.] Compute the budget sequences $\bar{f}_1, \ldots, \bar{f}_z$ with \cref{lem:budget-sequences}.
\item[5$'$.] If $z = 1$, let $\bar{F} \coloneqq \bar{f}_1$. Otherwise, compute the entry $\bar{F}(D)$ of $\bar{F} = \bar{f}_1 \mconv \cdots \mconv \bar{f}_z$ and a witness with \cref{lem:window-oracle}.
\item[6$'$.] Use the witness to obtain indices $t_1, \ldots, t_z$ with $\sum_l t_l = D$ and $\sum_l \bar{f}_l(t_l) = \bar{F}(D)$, and apply the union of change sets that attain $\bar{f}_1(t_1), \ldots, \bar{f}_z(t_z)$ to $\vg$. Return the resulting solution.
\end{enumerate}

\fastthm*

\begin{proof}
The assumption of the theorem provides a $(\rho, \varphi)$-oracle, which is general in the case of arbitrary profits.
We may assume $\alpha\leq1$, since decreasing $\alpha$ only strengthens the bound. We use this $\alpha$ in \cref{lem:fast-pools} and set $\varepsilon=\alpha$ in \cref{lem:window-oracle}.

By \cref{lem:budget-sequences}, we have $\bar{F}(D) = \Pi^\star$.
The change set that is applied in the last step has weight change at most $\sum_l t_l = D$ and profit change $\Pi^\star$.
Hence, the returned solution is feasible and has profit $p(\vg) + \Pi^\star$, which is optimal by \cref{cor:reduced}.

The first two steps take time $\Oh(n + W)$, and the pools and their budget sequences are computed in time $\Oh(k^{1+\alpha} \cdot \calT(3\bb W, 2\bb P) \cdot \Lam^{\Oh(1)})$ by \cref{lem:fast-pools,lem:budget-sequences}.
If $z\geq2$, we apply \cref{lem:window-oracle} to $z\leq6k/\bb$ sequences of radius $\bU=\bb W$. We set $V_0=1$ for a general oracle and $V_0=\bb P$ otherwise. The window contains $D$ because $D\leq W-1\leq\bU$.
Since $z\bU\leq6kW\leq12W^2$, the suppressed logarithmic factors are bounded by $\Lam^{\Oh(1)}$. Also $z^{1+\alpha+\lambda}\leq(6k)^{1+\alpha+\lambda}$.
The final step retrieves one witness per pool in $\Lam^{\Oh(1)}$ time per pool and reconstructs the solution in an additional $\Oh(n)$ time.
Altogether, the running time is
\[
  \Oh\bigl( n + k^{1 + \alpha + \lambda} \cdot \calT(3\bb W, 2\bb P) \cdot \Lam^{\Oh(1)} \bigr)
  = \Oh\bigl( n + k^{1 + \alpha + \lambda} \cdot W^{\rho} \cdot P^{\varphi} \cdot \Lam^{\Oh(1)} \bigr) ,
\]
where the last step uses $\bb = \Oh(\Lam^4)$.
The claim follows from $\Lam \leq 2 \log(2W)$.
\end{proof}

\arbcor*

\begin{proof}
An algorithm as in the assumption is a general $(\rho, 0)$-oracle, where $1\leq\rho<2$.
We apply \cref{thm:fast} with $\varphi = 0$, $\lambda = 0$ and $\alpha \coloneqq \varepsilon/2$.
The resulting running time is $\Oh(n + k^{1 + \varepsilon/2} \cdot W^\rho \cdot \log^{\gamma}(2W)) = \Oh(n + k \cdot W^{\rho + \varepsilon})$, because $k \leq 2W$.
\end{proof}

\subparagraph*{Real profits.}
Suppose the exact $(\min,+)$-product of two $s$-by-$s$ real matrices takes $\Oh(s^\tau)$ deterministic time, where $2\leq\tau\leq3$.
Negating the input and output entries gives a $(\max,+)$-product in the same time.
We apply the block reduction of Bremner et al.~\cite[Theorem~10]{BremnerCDEHILPT14} and recover a witness in the winning block.
Given two nonempty input arrays of lengths at most $N$, shift their supports to start at zero and subtract each array's minimum.
Write $A,B$ for the resulting arrays, choose $M$ as their largest entry, and set every out-of-range entry to $-2M-1$.
Put $s=\ceil{\sqrt N}$. For each $h\in[0,s]$, one square product computes
\[
 D_h(i,r)=\max_{0\leq j<s}\{A(is+j)+B(hs+r-j)\},
 \qquad 0\leq i,r<s .
\]
For each $t$ in the sum of the two finite index intervals, maximize $D_h(i,r)$ over triples with $t=(i+h)s+r$ and retain a maximizing $i$.
Indeed, for a valid pair of indices $is+j$ and $v$, dividing $j+v$ by $s$ gives a quotient $h\in[0,s]$ and a remainder $r\in[0,s-1]$.
A valid pair has nonnegative value, while any pair using padding has negative value.
Scanning the $s$ possible first indices in the retained block gives an attaining pair.
We then restore the original index shifts and add back the two minima. An empty input gives an empty convolution.
The $s+1$ products and $\Oh(s^3)$ additional operations give time $\Oh(N^{(1+\tau)/2})$ for convolution with witnesses.

Chan, Itakura, Ma and Yu~\cite[Corollary~4.9]{ChanIMY26} give $\tau=2.9997$ for all-pairs shortest paths on real-weighted graphs.
A three-layer acyclic graph encodes the two matrices as edge weights between consecutive layers, so distances from the first layer to the third give their $(\min,+)$-product.
Thus \cref{cor:arbitrary} yields a deterministic running time of $\Oh(n+kW^{1.99985+\varepsilon})$.
Since $k\leq 2W$, this is truly subcubic in $W$ for $0<\varepsilon<0.00015$.
The subsequent preprint of Essayag and Zabokritskiy~\cite[Theorem~1.1]{EssayagZ26} gives $\tau=2.9929729$ directly for finite real matrix entries.
Substituting this bound gives a running time of $\Oh(n+kW^{1.99648645+\varepsilon})$.
For integer inputs, Chen, Mao and Zhang~\cite[Lemma~5.1]{ChenMZ26} compute convolution values and witnesses in $\Otilde(N^{1.99985})$ bit operations times a polynomial in the input bit length.

\subsection{Witnesses for Bounded Integer Profits}\label{sec:integer-witnesses}

Jin, Park, Saha and Xu~\cite[Theorem~3]{JinPSX26} give a deterministic algorithm for the values of a bounded monotone convolution. We also use the extension to one monotone input stated after their theorem, which follows from the deterministic reduction of Bringmann, D\"urr and Polak~\cite[full version, Theorem~8]{BringmannDP24}.

\begin{theorem}[Bounded monotone convolution~{\cite{JinPSX26,BringmannDP24}}]\label{thm:jpsx}
Fix constants $\eta\geq0$ and $\varepsilon>0$. Given two arrays of length $N$ with integer entries in $[1,\floor{N^\eta}]$, at least one of which is non-decreasing, their $(\min,+)$-convolution can be computed deterministically in time $\Oh(N^{1+\eta/2+\varepsilon})$.
\end{theorem}

Bringmann and Cassis~\cite[full version, Lemma~9 and Appendix~B]{BringmannC22} recover maximizing indices by isolation and bit queries, and observe that the deterministic isolation method of Alon and Naor~\cite[Section~2.3]{AlonN96} applies.
Their index offsets preserve monotonicity and can add $\Oh(N)$ to the span.
Gokaj et al.~\cite[full version, Appendix~E]{GokajKST26} also apply Alon--Naor isolation to witness recovery inside an algorithm for bounded monotone convolution.
Here \cref{thm:jpsx} permits us to tag just one input, leaving the other monotone.
Each query then has span $\Oh(V)$ even when the original span bound $V$ is smaller than the length bound $N$.

\begin{lemma}[Witnesses for bounded monotone convolution]\label{lem:witness-oracle}
For every constant $\delta\in(0,1]$, there is a $(1+\delta,1/2)$-oracle.
\end{lemma}

\begin{proof}
Consider two monotone sequences of lengths at most $N$ and spans at most $V$, with $N,V\geq 1$. If either sequence is empty, the answer is empty. If $V\geq N^2$, the naive algorithm returns all values and witnesses in time $\Oh(N^2)\leq\Oh(N\sqrt V)$. Hence assume $V<N^2$ and $N\geq2$.

Shift the two supports to start at zero and subtract the minimum entry of each sequence. Let $n_1,n_2$ be their lengths. Increase each value by $V+1$ and prepend $N-n_j$ zeros to array $j$, obtaining two length-$N$ arrays $A,B$ indexed from zero. The original entries are now in $[V+1,2V+1]$. Each original output index $t$ corresponds to the padded index $t+2N-n_1-n_2$. At this index some pair of original entries has value at least $2V+2$, whereas a pair using padding has value at most $2V+1$. Thus every maximizing pair at this index uses original entries. We undo the additive shifts of values and indices when returning the witnesses.

\proofsubparagraph{Queries on subsets of indices.}
Write $C(t)=(A\mconv B)(t)$, and let $I_t$ be its set of maximizing indices in $A$. For any $U\subseteq [0,N-1]$ one convolution gives the bits
\[
  \bigl((2A+\mathbf{1}_U)\mconv(2B)\bigr)(t)-2C(t)
    =\mathbf{1}\{I_t\cap U\ne\emptyset\}\qquad(0\leq t\leq 2N-2).
\]
Indeed, an integer sum strictly below the maximum loses at least two after doubling. The tag is either zero or one. We obtain $C$ by first using the empty mask. Every query has entries in $[0,M]$ for $M=4V+3$, and $2B$ is non-decreasing. To use \cref{thm:jpsx}, reverse each of the two length-$N$ inputs and replace each entry $x$ by $M+1-x$. The transformed second array is non-decreasing, and its $(\min,+)$-convolution with the first gives the desired maximum at the reversed output index by subtraction from $2(M+1)$.

For any mask $U$, query $U$ and also its intersections with the $\ceil{\log N}$ sets of indices having a one in a given binary position. When $I_t\cap U$ is a singleton, the returned bits give its unique element. For every candidate $i$, check that $i\in U$, that $i$ and $t-i$ are valid indices, and that $A(i)+B(t-i)=C(t)$. This test also allows a valid candidate to be accepted when $I_t\cap U$ has more than one element.

\proofsubparagraph{Deterministic isolation.}
Let $s=4\ceil{\log(2N)}$, $c=\ceil{\log(128s)}$ and $\xi=2^{-c-2}$. We use the explicit sample space of almost independent bits used by Alon and Naor~\cite[Section~2.3]{AlonN96}. For these parameters it gives an enumerable family of $(\log(2N))^{\Oh(1)}$ masks $H\subseteq[0,N-1]$. For uniform $H$, every prescribed pattern on $j\leq c$ distinct indices has probability within $\xi$ of $2^{-j}$. All masks can be generated in $N(\log(2N))^{\Oh(1)}$ time. In particular every pattern on at most $c$ indices occurs.

Start a pass with $S=[0,N-1]$ and let $\mathcal K$ consist of all output indices still needing a witness. During a pass keep only indices $t$ with $I_t\cap S\ne\emptyset$. In each phase try the decoding procedure above for $U=S\cap H$ for every mask $H$ and remove every output for which a witness is found. If $1\leq |I_t\cap S|\leq c$, some mask selects exactly one of these indices, so $t$ is removed. Let $\mathcal K'$ denote the remaining outputs. If $\mathcal K'$ is empty, end the pass. Otherwise every $t\in\mathcal K'$ has more than $c$ witnesses in $S$.

We now choose a mask $H$ such that
\[
 |S\cap H|\leq \tfrac34 |S|,\qquad
 \bigl|\{t\in\mathcal K': I_t\cap S\cap H=\emptyset\}\bigr|
       \leq |\mathcal K'|/(2s).
\]
For uniform $H$, the expected size of $S\cap H$ is at most $(1/2+\xi)|S|$. For each $t\in\mathcal K'$, fix any $c$ of its witnesses in $S$. The probability that $H$ misses all of them is at most $2^{-c}+\xi$. By Markov's inequality and a union bound the probability of violating either displayed bound is at most
\[
 \tfrac43(1/2+\xi)+2s(2^{-c}+\xi)<1.
\]
We find a suitable mask by enumeration. Its size can be counted directly, and the query on $S\cap H$ tests which outputs it misses. Replace $S$ by $S\cap H$ and defer the missed outputs to the next pass. After at most $s$ phases the remaining mask is empty, since $N(3/4)^s<1$. Each phase defers at most $1/(2s)$ of the number of outputs at the start of the pass. Hence at least half the outputs of the pass acquire verified witnesses. Repeating for $\Oh(\log(2N))$ passes gives a witness for every output.

\proofsubparagraph{Time.}
We made $(\log(2N))^{\Oh(1)}$ convolution queries and spent $N(\log(2N))^{\Oh(1)}$ additional time. To make the bound uniform in $V$, choose a fixed reciprocal integer $h\leq\delta/2$, and let $\eta$ be the smallest positive multiple of $h$ with $N^\eta\geq M+1$. Since $1\leq V<N^2$, there are only constantly many such exponents for fixed $\delta$, and $N^\eta\leq (M+1)N^h$. Comparing integer powers suffices to select $\eta$.
Applying \cref{thm:jpsx} with $\varepsilon=\delta/4$ gives a time per query of
\[
  \Oh\bigl(N^{1+\eta/2+\delta/4}\bigr)
   =\Oh\bigl(N^{1+h/2+\delta/4}\sqrt{V}\bigr)
   =\Oh\bigl(N^{1+\delta/2}\sqrt{V}\bigr).
\]
The polylogarithmic number of queries is $\Oh(N^{\delta/2})$, so the total time is $\Oh(N^{1+\delta}\sqrt V)$, including the additional work.
The constant depends only on $\delta$. In this branch all normalized values and indices occupy $\Oh(\log N)$ bits.
\end{proof}

\intcor*

\begin{proof}
We may assume $0<\varepsilon\leq1$. Take $\delta=\varepsilon/4$ in \cref{lem:witness-oracle}. For $\rho=1+\delta$ and $\varphi=1/2$ we have $\lambda=\delta/2$. Apply \cref{thm:fast} with $\alpha=\varepsilon/4$. The running time is
\[
 \Oh\bigl(n+k^{1+3\varepsilon/8}W^{1+\varepsilon/4}
              P^{1/2}\log^\gamma(2W)\bigr)
   =\Oh\bigl(n+k W^{1+\varepsilon}\sqrt P\bigr),
\]
using $k\leq2W$ and $\log^\gamma(2W)=\Oh(W^{3\varepsilon/8})$ for fixed $\varepsilon$. If $P=\Oh(W)$, this gives $\Oh(n+W^{5/2+\varepsilon})$.
\end{proof}
\section{A Bound in Terms of the Profit Range}\label{sec:profit-parameter}

When profits are integral, we can also use the maximum within-class profit range as the sole item parameter.
Pawlewicz~\cite[Section~7]{Pawlewicz26} obtained a quartic bound by grouping changes according to their profit.
We use this pruning step once, then apply \cref{thm:main} to a sequence of profit thresholds on the reduced instance.

\begin{theorem}\label{thm:profit-parameter}
Let the profits be integral and let $P \coloneqq \pmax$.
For every fixed $\varepsilon>0$, an optimal solution of \mckp can be found deterministically in time $\Oh(n+P^{3+\varepsilon})$, or infeasibility can be reported.
\end{theorem}

\begin{proof}
First test feasibility as in \cref{sec:prelim}.
If $P=0$, a lightest item from each class gives an optimal solution.
If $W\leq P$, the result follows from \cref{thm:main} and the linear-time case $W=0$.
Assume henceforth that $1\leq P<W$.
Subtract the minimum weight and the minimum profit in each class from the respective entries, and subtract the sum of the weight offsets from the capacity.
We keep the original item indices.
The new weights are in $[0,W]$ and the new profits are in $[0,P]$.

\proofsubparagraph{A reference solution.}
Counting-sort the items by profit and distribute them to their classes in that order, in time $\Oh(n+P)$.
Keep a lightest item of each profit in each class, then discard dominated items by scanning in decreasing order of profit.
The remaining items in each class are in increasing order of both weight and profit when the scan order is reversed.
We can therefore compute the upper hulls and perform the slope selection of \cref{app:reference} in a further $\Oh(n)$ time.
If the most profitable choices fit, return them.
Otherwise the construction gives a feasible reference solution $\vg$ and a positive threshold slope $\mu$.
For every selection $\vx$, its supporting-line inequality gives
\[
   p(\vx)-p(\vg) \leq \mu \bigl(w(\vx)-w(\vg)\bigr).
\]
There is a skipped edge of slope $\mu$ whose weight exceeds the remaining capacity $c-w(\vg)$.
The profit gain along this edge is at most $P$, so $\mu(c-w(\vg))<P$.
Since $\vg$ is feasible, the difference between the optimal profit and $p(\vg)$ is an integer in $[0,P-1]$.

\proofsubparagraph{Pruning by profit change.}
Choose an optimum that changes as few classes of $\vg$ as possible.
Each changed class contributes a nonzero profit change in $[-P,P]$.
If a nonempty subset of its changes had zero total profit change, then applying just this subset to $\vg$ would give a nonnegative weight change by the supporting-line inequality.
Undoing the subset in the optimum would preserve its profit and feasibility and reduce the number of changed classes.
Thus no such subset exists.
The prefix-sum argument in the proof of \cref{lem:few-changes}, applied to profit changes with total in $[0,P-1]$, now bounds their number by $2P-1$.

Consider every remaining item, including those below the upper hull.
For each nonzero profit change $d\in[-P,P]$, retain the $2P$ candidates of smallest weight change, or all candidates if fewer exist.
Each class supplies at most one candidate for a fixed $d$.
If the chosen optimum uses a discarded candidate, some retained candidate with the same $d$ belongs to an unchanged class, since the optimum changes at most $2P-1$ classes.
Restore the reference item in the discarded candidate's class and make the retained change instead.
This preserves profit, does not increase weight, and reduces the number of discarded candidates used.
Consequently, a solution of optimal profit survives if we keep only the reference items and the retained candidates.
Grouping by $d$ and selecting within each group takes $\Oh(n+P)$ time.
Each group contains at most one candidate per class, so there are at most $2P\min\{m,2P\}\leq4P^2$ retained candidates.
Fix every class without a retained candidate to its reference item and deduct its weight from the capacity.
The remaining instance has at most $4P^2$ classes and at most $8P^2$ items, including their reference items.
If it has no classes, return $\vg$.

\proofsubparagraph{Searching for the optimal profit.}
Let $c'$ be the residual capacity.
In each remaining class $i$, let $b_i$ be its largest profit, and put $B=\sum_i b_i\leq 4P^3$.
For an integer threshold $t\in[0,B]$, give item $j$ in class $i$ the new weight $b_i-p_{ij}$ and the new profit $-w_{ij}$, and set the capacity to $B-t$.
A selection fits this capacity exactly when its original profit is at least $t$.
Maximizing its new profit minimizes its original weight.
Thus $t$ is attainable within the original weight budget precisely when the transformed instance is feasible and its optimal profit is at least $-c'$.
All transformed weight ranges are at most $P$.

Binary search finds the largest attainable threshold in $\Oh(\log(P+2))$ calls to \cref{thm:main}.
The solution returned for that threshold, together with the fixed reference items, is optimal for the original instance.

Each threshold instance has $\Oh(P^2)$ items and weight range at most $P$, so its parameter $k$ is at most $2P$.
Using \cref{thm:main} with exponent parameter $\varepsilon/2$, we spend $\Oh(P^{3+\varepsilon/2})$ time per call, handling a zero weight range by a linear scan.
Since $\log(P+2)=\Oh(P^{\varepsilon/2})$ for fixed $\varepsilon>0$ and $P\geq1$, the search takes $\Oh(P^{3+\varepsilon})$ time.
Preprocessing and reconstruction take $\Oh(n+P)$ time in total, which proves the claim.
\end{proof}

For $P\geq4$, the more precise estimate in \cref{sec:together} gives a running time of
$\Oh\bigl(n+P^3 2^{C'\sqrt{\log P\cdot\log\log P}}\bigr)$ for an absolute constant $C'$.
Indeed, each call has weight range at most $P$ and $k\leq2P$, and the logarithmic number of calls is absorbed by the exponential factor. The same estimate applies directly when $W\leq P$.

\subparagraph*{A subcubic bound in the profit range.}
Combining the threshold reduction with \cref{cor:arbitrary} gives a deterministic running time of $\Oh(n+P^{2.99985+\varepsilon})$ for every fixed $\varepsilon>0$.
When $1\leq W\leq P$, apply the real-profit bound from \cref{sec:fast-proofs} directly, using $k\leq 2W$.
When $1\leq P<W$, each threshold instance has $\Oh(P^2)$ items and weight range at most $P$.
Its parameter $k$ is therefore at most $2P$. Using exponent parameter $\varepsilon/2$ in \cref{cor:arbitrary} bounds the cost of each call by $\Oh(P^{2.99985+\varepsilon/2})$.
The $\Oh(\log(P+2))$ calls cost $\Oh(P^{2.99985+\varepsilon})$ in total, in addition to the one-time preprocessing and reconstruction.
A zero weight or profit range is handled in linear time.

\begin{corollary}\label{cor:two-ranges}
Suppose the profits are integral and $W=\wmax$ and $P=\pmax$ are both positive.
Set $s=\min\{W,P\}$, $S=\max\{W,P\}$ and $k_*=\min\{m,2s\}$.
For every fixed $\varepsilon>0$, \mckp can be solved deterministically in time
\[
   \Oh\bigl(n+k_* s^{1+\varepsilon}\sqrt S\bigr).
\]
\end{corollary}

\begin{proof}
For $W\leq P$, apply \cref{cor:integral} to the original instance.
For $P<W$, use the pruning step and the threshold search in the proof of \cref{thm:profit-parameter}.
There are at most $2Pk_*$ retained candidates and at most one additional reference item per retained candidate, so a threshold instance has $\Oh(Pk_*)$ items.
Its maximum weight range is at most $P$, its maximum profit range is at most $W$, and it has at most $m$ classes.
Apply \cref{cor:integral} with exponent parameter $\varepsilon/2$ to each threshold instance, handling a zero range directly in linear time.
Each call costs $\Oh(Pk_*+k_* P^{1+\varepsilon/2}\sqrt W)$.
The $\Oh(\log(P+2))$ calls therefore take $\Oh(k_* P^{1+\varepsilon}\sqrt W)$ time in total.
Adding the one-time $\Oh(n+P)$ preprocessing and the $\Oh(n)$ time to reconstruct the solution gives the claimed bound.
\end{proof}
\section{Conclusion}\label{sec:conclusion}

For every fixed $\varepsilon>0$, \cref{thm:main} solves \mckp for one capacity in deterministic time $\Oh(n+kW^{2+\varepsilon})$, where $W=\wmax$ is the maximum within-class weight range and $k=\min\{m,2W\}$.
The resulting bound $\Oh(n+W^{3+\varepsilon})$ improves on the quartic dependence on $W$ in Pawlewicz's algorithm~\cite{Pawlewicz26} for $\varepsilon<1$ and comes arbitrarily close to the cubic exponent of Vaughn's randomized algorithm~\cite{Vaughn26}.
The first partition bounds the number of classes in each pool where some optimum differs from the greedy selection. Regrouping then bounds the signed weight changes of the partial solutions.

The reduction to monotone convolution in \cref{thm:fast} separates the cost of the knapsack reduction from that of computing each convolution. For real profits, the shortest-path algorithm of Chan et al.~\cite{ChanIMY26} yields a running time of $\Oh(n+W^{2.99985+\varepsilon})$. For integral profits of maximum within-class range $P=\pmax$, we obtain $\Oh(n+W^{5/2+\varepsilon})$ when $P=\Oh(W)$. Applying Pawlewicz's profit-based pruning before searching over profit thresholds gives $\Oh(n+P^{3+\varepsilon})$ time independent of $W$. Using the faster algorithm in the same search reduces the running time to $\Oh(n+P^{2.99985+\varepsilon})$ (\cref{sec:profit-parameter}). Each bound holds for every fixed $\varepsilon>0$. The exponent $2.99985+\varepsilon$ gives a power saving over cubic when $0<\varepsilon<0.00015$.

Can the elementary algorithm of \cref{thm:main} achieve $\Otilde(n+W^3)$ using its current primitives of dynamic programming, direct convolution and deterministic balancing? The proof in \cref{sec:together} accumulates a loss in each round of regrouping. Reducing the block size lowers the cost per round but increases the number of rounds. A related question concerns the reduction itself. Suppose monotone convolution of two real sequences of length $N$ reports witnesses in deterministic time $\Oh(N^\rho)$ for some fixed $1\leq\rho<2$. Can a reduction using this algorithm solve MCKP with real profits in $\Otilde(n+kW^\rho)$ time, where $k=\min\{m,2W\}$? The bound of \cref{cor:arbitrary} currently incurs a factor $W^\varepsilon$ for each fixed $\varepsilon>0$.

For integral profits with $P=\Theta(W)$, can one reach $\Otilde(n+W^2)$ deterministically for MCKP? This is the scale achieved for ordinary \zoknapsack~\cite{Jin24,Bringmann24}. Zhou's power saving for \bknapsack assumes polynomially bounded integer inputs and uses randomization~\cite{Zhou26b}. For MCKP, the factor $k$ in \cref{cor:integral} leaves a gap when the number of classes is large. It remains open whether the class constraints permit exchanges as effective as those used for ordinary knapsack~\cite{ChenLMZ24}.

Random partitions and permutations also control partial weights in the knapsack algorithms of~\cite{BringmannDP24,HeX24}. To extend the present method to one of these algorithms, one would need a way to compute representatives for small groups and an exchange argument showing that regrouping preserves an optimum.

\section*{Disclosure of AI use}
GPT-6.2 and 6.3 Astra, Claude Fable 5.2, and Deep Review have been used to obtain the result and write the proofs.
Independent human verification is pending.

\bibliography{references}

\appendix
\section{Omitted Proofs}\label{app:proofs}

\subsection{Proof of Lemma~\ref{lem:reference}}\label{app:reference}

We restate the lemma for convenience.
The construction is the classical greedy algorithm for the linear relaxation~\cite{SinhaZ79,Dyer84,Zemel84}; our presentation follows~\cite[Proposition~3]{Pawlewicz26}.

\reflemma*

\begin{proof}
We describe the computation of $\vg$ in three steps and then prove its optimality for its own weight.

\proofsubparagraph{Preprocessing.}
We subtract the minimum weight of every class from the weights of its items and from the capacity.
This does not affect the statement of the lemma, and afterwards all weights lie in $[0, W]$.
We sort all $n$ items by their weights with counting sort in time $\Oh(n + W)$ and distribute them to their classes in this order.
Then the items of every class are sorted by weight.
An item is \emph{dominated} if its class contains another item that is not heavier and not less profitable.
A scan over every class removes all but one of the mutually dominating copies and all other dominated items.
Afterwards, the weights and the profits within every class are strictly increasing.
The lemma holds for the original instance if it holds for the instance without dominated items: every solution $\vx$ can be transformed into a solution without dominated items that is neither heavier nor less profitable.

\proofsubparagraph{Upper hulls.}
For every class $i$, we compute the vertices $v_{i,0}, v_{i,1}, \ldots, v_{i,\eta_i}$ of the upper convex hull of the points $(w_{ij}, p_{ij})$, $j \in N_i$, ordered by increasing weight.
Since the points are sorted, this takes linear time with a single scan~\cite{Andrew79}.
The vertex $v_{i,0}$ is the lightest item and $v_{i,\eta_i}$ is the heaviest and most profitable item of the class.
We call the step from $v_{i,a-1}$ to $v_{i,a}$ the \emph{upgrade} $(i,a)$.
It has a weight $\omega_{i,a} \in [1, W]$, which is the difference of the weights of the two vertices, and a slope $s_{i,a} > 0$, which is the difference of their profits divided by $\omega_{i,a}$.
By the concavity of the upper hull, $s_{i,1} > s_{i,2} > \cdots > s_{i,\eta_i}$.

\proofsubparagraph{Greedy selection.}
Let $B$ be the capacity minus the total weight of the vertices $v_{1,0}, \ldots, v_{m,0}$; we have $B \geq 0$ because the instance is feasible.
If the total weight of all upgrades is at most $B$, we let $\vg$ consist of the vertices $v_{i,\eta_i}$.
This solution is feasible and has the maximum profit among all solutions, and we report that it is optimal.
Otherwise, there is a unique slope $\mu$ of an upgrade such that the total weight of the upgrades with slope larger than $\mu$ is at most $B$, whereas the total weight of the upgrades with slope at least $\mu$ is larger than $B$.
The value $\mu$ can be found in time $\Oh(n)$ by a weighted variant of linear-time selection~\cite{BlumFPRT73}: we determine the median of the slopes, compute the total weight of the upgrades with larger slope, and recurse on the appropriate half of the upgrades.
Slopes are compared without divisions by cross-multiplication.

We take all upgrades with slope larger than $\mu$.
Then we go through the upgrades with slope exactly $\mu$ in an arbitrary order and take an upgrade whenever its weight does not exceed the remaining capacity.
For every class, the taken upgrades form a prefix $(i,1), \ldots, (i, a_i)$ of its upgrades, because the slopes of a class are strictly decreasing.
We set $g_i \coloneqq v_{i,a_i}$.
The solution $\vg$ is feasible.
By the choice of $\mu$, at least one upgrade with slope $\mu$ is not taken.
When it was considered, the remaining capacity was smaller than its weight, which is at most $W$.
Since the remaining capacity never increases, we obtain $c - w(\vg) < W$.

\proofsubparagraph{Optimality for its own weight.}
For every class $i$, all upgrades $(i,a)$ with $a \leq a_i$ have slope at least $\mu$ and all upgrades with $a > a_i$ have slope at most $\mu$.
Hence, the vertex $g_i = v_{i,a_i}$ maximizes the value $p_{ij} - \mu \cdot w_{ij}$ among all vertices $j$ of the upper hull of class $i$.
Every item of class $i$ lies on or below the upper hull, that is, on or below a convex combination of two vertices.
Therefore $p_{ij} - \mu \cdot w_{ij} \leq p_{i g_i} - \mu \cdot w_{i g_i}$ for all $j \in N_i$.
For every solution $\vx$ with $w(\vx) \leq w(\vg)$, summing over all classes yields
\[
  p(\vx) \leq p(\vg) + \mu \cdot \bigl( w(\vx) - w(\vg) \bigr) \leq p(\vg),
\]
where the last inequality uses $\mu > 0$.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:balancing}}\label{app:balancing}

\ballemma*

\begin{proof}
We may assume that all vectors are non-zero, since the claimed inequality is trivial for the zero vector.

\proofsubparagraph{A moment bound.}
Let $\va \in \Z^d$, let $\sigma_1, \ldots, \sigma_d$ be independent random variables that are uniformly distributed in $\{-1, 1\}$, and let $X \coloneqq \langle \va, \vsigma \rangle$.
We claim that
\begin{equation}\label{eq:moment}
  \E\bigl[ X^{2\theta} \bigr] \leq \bigl( \theta \cdot \norm{\va}^2 \bigr)^\theta .
\end{equation}
Expanding the power and using the independence of the signs, we see that $\E[X^{2\theta}]$ is the sum of the terms $\frac{(2\theta)!}{e_1! \cdots e_d!} \prod_{c=1}^{d} a_c^{e_c} \, \E[\sigma_c^{e_c}]$ over all $e_1, \ldots, e_d \in \Z_{\geq 0}$ with $e_1 + \cdots + e_d = 2\theta$.
Since $\E[\sigma_c^{e}]$ is $1$ for even $e$ and $0$ for odd $e$, only the terms with even exponents $e_c = 2 j_c$ remain.
Using $(2j)! \geq 2^j \cdot j!$ for all $j \geq 0$, we obtain
\[
  \E\bigl[ X^{2\theta} \bigr] = \sum_{j_1 + \cdots + j_d = \theta} \frac{(2\theta)!}{(2j_1)! \cdots (2j_d)!} \prod_{c=1}^{d} a_c^{2j_c}
  \leq \frac{(2\theta)!}{2^\theta \cdot \theta!} \sum_{j_1 + \cdots + j_d = \theta} \frac{\theta!}{j_1! \cdots j_d!} \prod_{c=1}^{d} \bigl(a_c^2\bigr)^{j_c} .
\]
By the multinomial theorem, the last sum equals $(a_1^2 + \cdots + a_d^2)^\theta = \norm{\va}^{2\theta}$.
Moreover, $\frac{(2\theta)!}{2^\theta \cdot \theta!} = 1 \cdot 3 \cdot 5 \cdots (2\theta-1) \leq \theta^\theta$ by the inequality of arithmetic and geometric means.
This proves~\eqref{eq:moment}; it is a special case of the Khintchine inequality, see~\cite{Haagerup81}.

\proofsubparagraph{The potential.}
For $j \in [h]$, let $v_j$ be the smallest power of two with $v_j \geq \norm{\va^{(j)}}^2$; thus $v_j < 2 \norm{\va^{(j)}}^2$.
For $c \in [0, d]$ and fixed signs $\sigma_1, \ldots, \sigma_c$, we define the potential
\[
  \Phi_c(\sigma_1, \ldots, \sigma_c) \coloneqq \sum_{j=1}^{h} \frac{\E\bigl[ \langle \va^{(j)}, \vsigma \rangle^{2\theta} \mid \sigma_1, \ldots, \sigma_c \bigr]}{(2\theta \cdot v_j)^\theta} ,
\]
where the expectation is taken over independent uniformly random signs $\sigma_{c+1}, \ldots, \sigma_d$.
By~\eqref{eq:moment}, we have $\Phi_0 \leq h \cdot 2^{-\theta} < 1$.
Furthermore, $\Phi_c(\sigma_1, \ldots, \sigma_c)$ is the average of $\Phi_{c+1}(\sigma_1, \ldots, \sigma_c, 1)$ and $\Phi_{c+1}(\sigma_1, \ldots, \sigma_c, -1)$.
Hence, if we fix the signs one after another and always choose the sign $\sigma_{c+1}$ that leads to the smaller potential, the potential never increases, and we end up with a vector $\vsigma$ with $\Phi_d(\vsigma) < 1$.
All summands of the potential are non-negative.
Thus, $\langle \va^{(j)}, \vsigma \rangle^{2\theta} < (2\theta \cdot v_j)^\theta$ for every $j \in [h]$, which implies
\[
  \abs{\langle \va^{(j)}, \vsigma \rangle} < \sqrt{2\theta \cdot v_j} < 2\sqrt{\theta} \cdot \norm{\va^{(j)}} .
\]

\proofsubparagraph{Evaluating the potential.}
It remains to show how the two candidate potentials can be compared efficiently.
Consider a vector $\va = \va^{(j)}$ and the situation in which the signs $\sigma_1, \ldots, \sigma_c$ are fixed.
Let $y \coloneqq \sum_{c' \leq c} a_{c'} \sigma_{c'}$ be the fixed part and $Z \coloneqq \sum_{c' > c} a_{c'} \sigma_{c'}$ the random part of the scalar product, and let $\mu_e \coloneqq \E[Z^e]$ for $e \in [0, 2\theta]$.
By symmetry, $\mu_e = 0$ for odd $e$.
The binomial theorem yields
\begin{equation}\label{eq:cond-moment}
  \E\bigl[ \langle \va, \vsigma \rangle^{2\theta} \mid \sigma_1, \ldots, \sigma_c \bigr] = \E\bigl[ (y + Z)^{2\theta} \bigr] = \sum_{e \in [0, 2\theta],\ e \text{ even}} \binom{2\theta}{e} \cdot y^{2\theta - e} \cdot \mu_e .
\end{equation}
Now let $\alpha \coloneqq a_{c+1}$ and write $Z = \alpha \sigma_{c+1} + Z'$, where $Z'$ is the random part after the sign $\sigma_{c+1}$ has been fixed, and let $\mu'_e \coloneqq \E[Z'^e]$.
Since $\sigma_{c+1}$ and $Z'$ are independent, we have for every even $e \in [0, 2\theta]$
\begin{equation}\label{eq:moment-recurrence}
  \mu_e = \sum_{e' \in [0, e],\ e' \text{ even}} \binom{e}{e'} \cdot \alpha^{e'} \cdot \mu'_{e - e'} .
\end{equation}
The coefficient of $\mu'_e$ in~\eqref{eq:moment-recurrence} is $1$.
Therefore, the moments $\mu'_0 = 1, \mu'_2, \ldots, \mu'_{2\theta}$ can be computed from the moments $\mu_0, \mu_2, \ldots, \mu_{2\theta}$ in this order with $\Oh(\theta^2)$ arithmetic operations.
Conversely, \eqref{eq:moment-recurrence} allows us to compute the moments of the random part when a coordinate is added to it.

\proofsubparagraph{The algorithm.}
We precompute the binomial coefficients $\binom{e}{e'}$ for all $0 \leq e' \leq e \leq 2\theta$.
For every vector $\va^{(j)}$, we compute $v_j$ and the moments of $\langle \va^{(j)}, \vsigma \rangle$ for uniformly random signs, starting with the empty sum and adding the non-zero entries one after another with~\eqref{eq:moment-recurrence}.
Then we fix the signs in the order $\sigma_1, \ldots, \sigma_d$.
If the coordinate $c+1$ is zero in all vectors, we set $\sigma_{c+1} \coloneqq 1$.
Otherwise, for every vector $\va^{(j)}$ with a non-zero entry in coordinate $c+1$, we compute the moments $\mu'_e$ with~\eqref{eq:moment-recurrence} and evaluate~\eqref{eq:cond-moment} for both choices of $\sigma_{c+1}$, that is, with the fixed parts $y + \alpha$ and $y - \alpha$ and the moments $\mu'_e$.
The summands of the potential that belong to the other vectors do not depend on $\sigma_{c+1}$.
Hence, we can determine the better sign by comparing two sums of the form $\sum_j A_j / v_j^{\,\theta}$ with non-negative integers $A_j$.
As the numbers $v_j$ are powers of two, both sums can be multiplied by a common power of two such that only integers have to be compared.
Finally, we update the fixed parts and the moments of the affected vectors.

\proofsubparagraph{Running time.}
We skip the zero vectors in $\Oh(h)$ time. If $\nu=0$, we return the all-positive signing in $\Oh(d)$ additional time. Otherwise, we compute the binomial coefficients with $\Oh(\theta^2)$ additions and distribute the non-zero entries to their coordinates in $\Oh(d+\nu)$ time.
For a non-zero vector, the number $v_j$ is found by repeated doubling with $\Oh(\log(d\Delta + 2)) = \Oh(\theta)$ operations, where we use the assumption $\log(d\Delta + 2) \leq 2\theta$.
Apart from this, the algorithm performs $\Oh(\theta^2)$ arithmetic operations for every non-zero entry, both in the initialization and when the corresponding sign is fixed, plus $\Oh(d)$ operations for the coordinates that are zero in all vectors.
Since there are at most $\nu$ non-zero vectors, this amounts to $\Oh(d + h + \nu \cdot \theta^2)$ operations.
All fixed parts and random parts have absolute value at most $d\Delta$.
Thus, the moments are non-negative integers bounded by $(d\Delta)^{2\theta}$, the binomial coefficients are at most $4^\theta$, and the values of~\eqref{eq:cond-moment} are at most $(4 d\Delta)^{2\theta}$.
The powers of two that are used for the comparison are bounded by $(2 d \Delta^2)^\theta$.
Consequently, all numbers have $\Oh(\theta \cdot \log(d\Delta + 2))$ bits.
In base $2^{\ceil{\log(d\Delta+2)}}$, each such integer has $\Oh(\theta)$ digits.
Addition, subtraction and comparison use $\Oh(\theta)$ digit operations, and schoolbook multiplication uses $\Oh(\theta^2)$.
The $\Oh(\nu\theta^2)$ arithmetic operations on these integers therefore take $\Oh(\nu\theta^4)$ time. Including the scans of the vectors and coordinates gives the claimed $\Oh(d+h+\nu\theta^4)$ bound.
\end{proof}

\end{document}